\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,array,booktabs,longtable,enumitem,microtype}
\microtypesetup{expansion=false}
\usepackage[margin=1.05in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
urlcolor=MidnightBlue,pdftitle={Monogenic Galois extensions: a counting programme},
pdfauthor={Hanson Smith and Paul M. Voutier}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\bm}{\boldsymbol{m}}

\newcommand{\bbF}{\mathbb{F}}
\newcommand{\bbQ}{\mathbb{Q}}

\newcommand{\bbZ}{\mathbb{Z}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}

\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fl}{\mathfrak{l}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fP}{\mathfrak{P}}

\newcommand{\GQ}{G_{\bbQ}}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\bbCl}{Cl}
\DeclareMathOperator{\Dic}{Dic}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Imag}{Im}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\bbReal}{Re}
\DeclareMathOperator{\bbReg}{Reg}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\Ord}{Ord}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\setlist{leftmargin=*,itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[2]

\title[Monogenic Galois extensions]{Monogenic Galois extensions:\\a counting programme}

\author{Hanson Smith}
\address{Department of Mathematics, California State University San Marcos,
333 S. Twin Oaks Valley Road, San Marcos, CA 92096, USA}
\email{hsmith@csusm.edu}

\author{Paul M. Voutier}
\address{London, United Kingdom}
\email{paul.voutier@gmail.com}

\date{\today}


\begin{document}

\begin{abstract}
We describe our ongoing programme for counting monogenic Galois number fields
according to their Galois groups, along with our progress to date and
outstanding conjectures and questions in this area.

Our results, open problems, and conjectures take three forms:
\begin{enumerate}
    \item growth results for the number of such fields when
ordered by absolute discriminant in cases where infinitely many such
fields exist;
    \item finiteness results and even the determination of all such fields for
some Galois groups;
    \item nonexistence results (e.g., no monogenic abelian number fields of degree $34$).
\end{enumerate}
This AI-assisted report is intended to share our initial findings and to
encourage interest and collaboration in this topic, where many problems remain open. Ultimately, we aim for human understanding, exposition, and dissemination.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}

\tableofcontents


\section{Introduction}
\label{sec:intro}

A number field $K$ is \emph{monogenic} if
$\cO_{K} = \bbZ[\alpha]$ for some $\alpha \in \cO_{K}$.
Such an $\alpha$ gives a power integral basis
$1,\alpha,\ldots,\alpha^{[K:\bbQ]-1}$.
Every quadratic field is monogenic. For larger degrees, as is well known, not all fields are monogenic.

A \emph{$G$-extension} is a Galois extension $K/\bbQ$ with
$\Gal(K/\bbQ) \simeq G$, and therefore has degree $|G|$.
Put
\begin{align*}
\Delta_{K} = |\Disc(K)|
\quad \text{ and } \quad
N_{G}(X) = \# \left\{ K:\Gal(K/\bbQ) \simeq G,\ \Delta_{K} \leq X \right\},
\end{align*}
and let $M_{G}(X)$ count the monogenic fields in this set.

\begin{conjecture}
\label{conj:density}

Let $G$ be a finite group with $|G| > 2$. If $N_{G}(X) \to \infty$ as
$X \to \infty$, then
\begin{align*}
M_{G}(X) = o\left( N_{G}(X) \right) \qquad \text{as } X \to \infty.
\end{align*}
\end{conjecture}

It would be interesting to determine the order of growth of $M_{G}(X)$,
beyond the assertion of Conjecture~\ref{conj:density}. For $G = S_{3}$,
Theorem~\ref{thm:other} gives a power saving relative to $N_{G}(X)$.

\subsection{Origin, purpose, and status}

This project grew out of a question asked by Anwesh Ray after the first
author's talk at ICDEPRA 2026. It prompted an investigation, initially
with ChatGPT, of monogenic cyclic cubic fields. The resemblance to
Marie-Nicole Gras's work led to discussions between the authors and to
further experiments with ChatGPT and Claude.

We are preparing separate, human-written papers for some of the results
stated below. In the meantime, we invite others to investigate, improve,
and extend these results and techniques.

AI systems assisted with developing and explaining the arguments.
We make no general claim of priority. Corrections to the mathematics or
its attribution are welcome.

\section{Main results}

Recall that the dihedral group $D_{m}$ is defined as
$D_{m} = \left\langle r,s:r^{m} = s^{2} = 1,\ srs = r^{-1} \right\rangle$, of order $2m$.
In embedding statements, we put $D_{1} = C_{2}$. For $m \geq 2$, the dicyclic group $\Dic_{m}$, of order $4m$, is defined by
\begin{align*}
\Dic_{m} = \left\langle x,y:x^{2m} = 1,\ y^{2} = x^{m},\ yxy^{-1} = x^{-1} \right\rangle.
\end{align*}

Let $n = |G| > 2$, and let $p$ be the smallest prime dividing $n$.
We first consider groups satisfying the following condition:
\begin{align}
\label{eq:central-p}
\text{every element of order $p$ in $G$ is central (i.e., commutes with every element of $G$).}
\end{align}
Then $T = \left\{ g \in G:g^{p} = 1 \right\} \simeq C_{p}^{r}$ is a characteristic central subgroup of $G$.
Recall that a subgroup $H$ of $G$ is a \textit{characteristic subgroup} if it stays fixed under
every automorphism of $G$.

Set
\begin{align}
\label{eq:parameters}
b = \frac{|T|-1}{p-1}
\quad \text{ and } \quad
d = n(1-1/p).
\end{align}
There are $b$ subgroups of order $p$ in $T$.
The exponent $d$ is the tame discriminant contribution of inertia
of order $p$.

\subsection{Density-zero results}

We use the relation $A(X) \ll B(X)$ to indicate $A(X)$ is less than a constant times $B(X)$ for sufficiently large $X$. This is interchangeable with $A(X) = O(B(X))$. Likewise, $A(X) \asymp B(X)$ indicates $A(X)$ and $B(X)$ have the same order of growth; i.e., $A(X) \ll B(X) \ll A(X).$ A subscript is often used to indicate the dependence of the implied constants on particular parameters. The stronger relation $\sim$ indicates the ratio of two quantities tends to 1. The notation $A(X) = o(B(X))$ indicates the ratio $A(X)/B(X)$ goes to 0.

\begin{theorem}
\label{thm:main}
Suppose \eqref{eq:central-p} holds and $G/T$ embeds in $D_{m}\times H$,
with $m$ odd and $H$ a finite nilpotent group. Then
\begin{align*}
N_{G}(X) \asymp_{G} X^{1/d}(\log X)^{b-1},\qquad
M_{G}(X) = o_{G}\left( X^{1/d}(\log X)^{b-1} \right).
\end{align*}
In particular, Conjecture~$\ref{conj:density}$ holds in this case.
\end{theorem}

This includes every abelian group $G$ with $|G| > 2$, every nilpotent group $G$
satisfying \eqref{eq:central-p}, and all dicyclic groups.

Regarding $N_{G}(X)$, Wright \cite[Theorem~I.1]{Wright} proves the stronger asymptotic
$N_{G}(X) \sim c_{G}X^{1/d}(\log X)^{b-1}$ for abelian groups $G$.
Koymans--Pagano \cite[Theorem~1.1]{KP} prove it for nilpotent groups $G$ satisfying
\eqref{eq:central-p}.

We now provide a sample of our results for each of the classes of results mentioned
in our abstract. More such results can be found in the relevant sections that
follow.

\begin{theorem}
\label{thm:other}
Conjecture~$\ref{conj:density}$ holds for $S_{3}$ and $D_{4}$. More precisely,
\begin{align*}
M_{S_{3}}(X) \ll X^{1/5},\qquad N_{S_{3}}(X) \asymp X^{1/3},
\end{align*}
and
\begin{align*}
M_{D_{4}}(X) = o\left( X^{1/4}(\log X)^{2} \right),\qquad
N_{D_{4}}(X) \asymp X^{1/4}(\log X)^{2}.
\end{align*}
\end{theorem}

\begin{remark}
In fact, we have shown that $M_{S_{3}}(X) \asymp X^{1/7}$. However, the proof
is too long for this document. It will be available shortly.
\end{remark}

\subsection{Finiteness results}

Here is an example of our finiteness results.

\begin{theorem}
\label{thm:finite}
If $(|G|,6) = 1$ and every prime-order element is central, only finitely
many $G$-extensions are monogenic.
\end{theorem}

\subsection{Nonexistence results}

Here is an example of our nonexistence results.

\begin{theorem}
\label{thm:small-abelian-degrees}
There are no monogenic abelian fields of degree
$34,38,57,62,76,85,93$ or $94$.
Moreover, if $\ell \equiv 1\pmod{15}$ is prime, there are no
monogenic abelian fields of degree $2\ell$.
\end{theorem}

\subsection{Strategy and coverage}
\label{subsec:strategy}

For a Galois extension $K/\bbQ$ with Galois group $G$ and
$g \in G\setminus\{1\}$, define the ideal
\begin{align*}
\fa_{g} = \left( x-gx:x \in \cO_{K} \right).
\end{align*}
If $\cO_{K} = \bbZ[\alpha]$, then
\begin{align*}
\fa_{g} = (\alpha-g\alpha).
\end{align*}

In Section~\ref{sec:arithmetic}, we use ramification groups to determine
the prime ideal factorisation of $\fa_{g}$ and establish congruences
between the norms of $\alpha-g\alpha$. These congruences provide restrictions
on the ramified primes of monogenic extensions.

The proof of Theorem~\ref{thm:main} occupies Sections~\ref{sec:analytic}--\ref{sec:global}.
Under \eqref{eq:central-p}, we fix $L = K^{T}$ and parametrise the extensions $K$
using characters with values in $T$. We count these extensions using tuples
of squarefree integers and apply sieves based on the congruences established
in Section~\ref{sec:arithmetic}. Bounds for the number of extensions $K$
for each $L$ then allow us to sum over all $L$. The case of cyclic cubic
fields is treated separately using their index forms.

For $S_{3}$-extensions, in Section~\ref{sec:s3} we distinguish two cases
according to the signs of certain products of conjugate differences.
In one case, fractional-linear transformations restrict the possible defining
sextic forms; in the other, we reduce the problem to a Pell equation.
For $D_{4}$-extensions, in Section~\ref{sec:dihedral} we combine restrictions on
inertia and decomposition groups with existing counting results for extensions
satisfying prescribed local conditions.

Our finiteness results in Section~\ref{sec:finiteness} are obtained by
restricting the ramified primes to finite sets. In Section~\ref{app:local},
we establish nonexistence results by comparing the number of prime ideals
of a given residue degree with the number of irreducible polynomials of that
degree over the corresponding finite field. For abelian extensions, we also
use results of Gras and Akizuki--Ota to exclude infinitely many degrees.

In Section~\ref{sec:open}, we discuss possible extensions of our techniques
and show that common index divisors alone cannot establish nonexistence of
monogenic $S_{n}$-extensions for $n \geq 9$.

Table~\ref{tab:overview} summarises our results and outstanding cases.

\begin{longtable}{@{}L{.42\textwidth}L{.23\textwidth}L{.27\textwidth}@{}}
\caption{Monogenic Galois extensions: our results and outstanding cases.}
\label{tab:overview}
\\
\toprule Group or family & Conclusion & Location\\ \midrule\endfirsthead
\toprule Group or family & Conclusion & Location\\ \midrule\endhead
Abelian groups $G$, $|G| > 2$ & Density zero & Theorem~\ref{thm:main}\\
Nilpotent groups $G$ satisfying \eqref{eq:central-p} & Density zero & Theorem~\ref{thm:main}\\
$\Dic_{m}$, $m \geq 2$, and products with odd-order nilpotent groups
 & Density zero & Corollary~\ref{cor:families}\\
$S_{3},D_{4}$ & Density zero & Subsections~\ref{subsec:s3-equal}--\ref{subsec:s3-mixed}, \ref{subsec:dihedral-count}\\
$(|G|,6) = 1$, all prime-order elements central & Finitely many
 & Theorem~\ref{thm:finite}\\
Abelian groups of orders $34,38,57,62,76,85,93,94$
 & None monogenic & Theorem~\ref{thm:small-abelian-degrees}\\
Further bounded-exponent and semidirect-product families
 & None monogenic & Subsection~\ref{subsec:bounded-exponent}\\
$S_{5},S_{6},S_{7},S_{8}$, $A_{5},A_{6},A_{7}$,\newline
$A_{9},A_{11},\PSL_{2}(7)$
 & None monogenic & Subsection~\ref{subsec:smallgroups}\\
$A_{4},S_{4},D_{5},D_{7},\SL_{2}\left( \bbF_{3} \right),\SL_{2}\left( \bbF_{5} \right)$
 & Not settled here & Subsections~\ref{subsec:open-quotient}--\ref{subsec:open-inertia}\\
Symmetric groups $S_{n}$, $n \geq 9$ & Not settled here & Subsection~\ref{subsec:large-symmetric}\\
\bottomrule
\end{longtable}

\section{Ramification restrictions for monogenic Galois extensions}
\label{sec:arithmetic}

Let $K/\bbQ$ be Galois, of degree $n$ and with Galois group $G$.
For $\fP \mid q$, normalise $v_{\fP}(\fP) = 1$ and put
$i_{\fP}(g) = v_{\fP}\left( \fa_{g} \right)$ for $g \in G\setminus\{1\}$.
Write $D_{\fP},I_{\fP},G_{j}(\fP)$ for the decomposition, inertia, and lower
ramification groups. Then $i_{\fP}(g) = 0$ for $g \notin I_{\fP}$ and $i_{\fP}(g) = 1$ for
$g \in I_{\fP}\setminus G_{1}(\fP)$.
For $g \in I_{\fP}\setminus\{1\}$, $i_{\fP}(g) \geq j+1$ is equivalent to
$g \in G_{j}(\fP)$.
These identifications follow by approximation in the completion when
$g \in D_{\fP}$. If $g \notin D_{\fP}$, the Chinese remainder theorem \cite[I, (3.6)]{Neukirch}
produces an $x-gx$ that is a unit at $\fP$.

\begin{lemma}
\label{lem:difference}
Suppose $\cO_{K} = \bbZ[\alpha]$, and for each $g \in G\setminus\{1\}$ put
$A_{g} = \Nm_{K/\bbQ}(\alpha-g\alpha)$. For each rational prime $q$, let
$e_{q},f_{q}$ be the ramification index and residue degree at the primes above $q$.
Then
\begin{align}
\label{eq:ideal}
(\alpha-g\alpha)& = \fa_{g},\\
\label{eq:norm}
v_{q}\left( \left| A_{g} \right| \right)& = f_{q}\sum_{\fP \mid q}i_{\fP}(g),\\
\label{eq:product}
\prod_{g \neq 1}\left| A_{g} \right|& = \Delta_{K}.
\end{align}
The absolute ideal norm is $\Nm\left( \fa_{g} \right) = \left| A_{g} \right|$.
Moreover, for every $x \in G$, $x\left( \fa_{g} \right) = \fa_{xgx^{-1}}$, and for
every integer $u$ with $(u, \ord(g)) = 1$,
$\fa_{g^{u}} = \fa_{g}$.
For a central element $g \neq 1$ and any $\fP \mid q$, \eqref{eq:norm} becomes
$v_{q}\left( \left| A_{g} \right| \right) = \left( n/e_{q} \right)i_{\fP}(g)$.
\end{lemma}

\begin{proof}
For $F \in \bbZ[X]$, $F(\alpha)-F(g\alpha)$ is divisible by
$\alpha-g\alpha$. Taking $F(X) = X$ gives equality of ideals.
Applying an automorphism proves equivariance.
Telescoping $x-g^{u}x$ gives $\fa_{g^{u}} \subseteq \fa_{g}$;
expressing $g$ as a power of $g^{u}$ gives the reverse inclusion.
Ideal norms prove \eqref{eq:norm}. The derivative of the minimal
polynomial of $\alpha$, evaluated at $\alpha$, is $\prod_{g \neq 1}(\alpha-g\alpha)$ and
generates the different \cite[III, (2.4) and (2.9)]{Neukirch}, proving \eqref{eq:product}.
For a central element $g$, equivariance makes $i_{\fP}(g)$ the same at every
prime above $q$; there are $n/\left( e_{q}f_{q} \right)$ such primes.
\end{proof}

For a finite set $S$ of rational primes set
\begin{align}
\label{eq:boundedset}
\cB(n,S) =
\left\{ \prod_{q \in S}q^{u_{q}}:u_{q} \in \bbZ,\ 0 \leq u_{q} \leq n\left( 1+v_{q}(n) \right) \right\},
\qquad B(n,S) = \max \cB(n,S).
\end{align}
For $g \neq 1$, the bound for the different in \cite[III, (2.6)]{Neukirch} gives
\begin{align}
\label{eq:localbound}
v_{q}\left( \Delta_{K} \right) \leq n\left( 1+v_{q}(n) \right),\qquad
i_{\fP}(g) \leq e_{q}-1+e_{q}v_{q}\left( e_{q} \right).
\end{align}
Thus, if $K$ is monogenic and $\fa_{g}$ is supported above $S$,
then $\Nm \left( \fa_{g} \right) \in \cB(n,S)$. Also degree-$n$ Galois fields unramified outside
$S$ have bounded discriminant and hence form a finite set by Hermite's finiteness theorem \cite[III, (2.16)]{Neukirch}.

\begin{lemma}
\label{lem:congruences}
Suppose $\cO_{K} = \bbZ[\alpha]$. Let $q$ be a rational prime and let
$\fP \mid q$ be a prime ideal of $\cO_{K}$.
If $t \in Z(G)\cap I_{\fP}$ and $g \in G$ with $g \neq 1$ and $gt \neq 1$, then
$A_{gt} \equiv A_{g}\pmod{q}$.
If $U \leq Z(G)\cap I_{\fP}$ and $L = K^{U}$, then
\begin{align*}
\Nm_{K/L}(x) \equiv x^{|U|}\pmod{\fP}\qquad\left( x \in \cO_{K} \right).
\end{align*}
The residue fields at $\fP$ and $\fP\cap L$ coincide.
\end{lemma}

\begin{proof}
Centrality gives
$y(\alpha-gt\alpha) \equiv y\alpha-yg\alpha\pmod{\fP}$ for every $y \in G$.
Multiply over $y$; both products are integers.
For the second assertion multiply $u(x) \equiv x\pmod{\fP}$ over $u \in U$.
The relative decomposition and inertia groups are both $U$,
so the relative residue degree is one.
\end{proof}

\subsection{Gras's congruence for central elements of inertia groups}

For $e \mid n$, $e > 1$, let $\cA(n,e)$ be the primes
$q \equiv 1\pmod{e}$ for which, for an element $\zeta$ of order $e$
in $\bbF_{q}^{\times}$,
\begin{align}
\label{eq:admissible}
\left( \frac{\zeta^{u}-1}{\zeta-1} \right)^{2n} = 1
\quad\text{for every }(u,e) = 1.
\end{align}
Changing the primitive root does not change this condition: the new
ratios are quotients of the old ones.

\begin{proposition}
\label{prop:central}
Let $e > 1$ be a divisor of $n$. If $K$ is monogenic and a central element
$z \in G$ of order $e$ belongs to an inertia group at a prime $q \nmid e$,
then $q \in \cA(n,e)$.
For fixed $n$ and $e$ with $e \notin \{2,3,4,6\}$, the set
$\cA(n,e)$ is finite.
\end{proposition}

\begin{proof}
The tame character $s \mapsto s(\pi)/\pi\bmod\fP$, for a uniformiser
$\pi$, has kernel $G_{1}(\fP)$. Its value $\zeta$ at $z$
has order $e$. Centrality and compatibility with decomposition
conjugation make $\zeta$ fixed by residue Frobenius.
Hence $\zeta \in \bbF_{q}^{\times}$.

For $(u,e) = 1$, Lemma~\ref{lem:difference} gives
$\fa_{z^{u}} = \fa_{z}$, so the quotient
$\left( \alpha-z^{u}\alpha \right)/(\alpha-z\alpha)$ is a unit.
Every conjugate of its denominator has valuation one at $\fP$.
Telescoping its numerator shows that every conjugate of the unit
reduces to $\left( \zeta^{u}-1 \right)/(\zeta-1)$.
Taking its norm, which is $\pm1$, and squaring proves
\eqref{eq:admissible}.

If $\varphi(e) \geq 4$, choose $1 < u < e-1$ prime to $e$.
The cyclotomic unit $c = \left( 1-\zeta_{e}^{u} \right)/\left( 1-\zeta_{e} \right)$ is not a root of unity,
since in the standard embedding its absolute value is
$\sin(\pi u/e)/\sin(\pi/e) > 1$.
Every prime in $\cA(n,e)$ divides the nonzero integer
$\Nm_{\bbQ\left( \zeta_{e} \right)/\bbQ}\left( c^{2n}-1 \right)$.
The other possibilities for $e > 1$ are exactly $2,3,4,6$.
\end{proof}

For abelian extensions this is Gras's necessary condition
\cite[equation~(1), p.~2]{Gras84}. For $e \in \{2,3,4,6\}$, the ratios
in \eqref{eq:admissible} are roots of unity.

\section{Counting and sieving ramification data}
\label{sec:analytic}

Fix a prime $p$, an integer $k \geq 1$, and a finite set $S$ of primes.
Let $\cP(S)$ be the set of primes $q \notin S$ with $q \equiv 1\pmod{p}$.
An admissible tuple $\bm = \left( m_{1},\ldots,m_{k} \right)$ consists of
pairwise coprime squarefree positive integers supported on $\cP(S)$.
For a positive integer $m$, let $\omega(m)$ denote the number of its
distinct prime divisors. Write
\begin{align*}
P(\bm) = m_{1} \cdots m_{k},\qquad
w(\bm) = (p-1)^{\omega(P(\bm))}.
\end{align*}
There are $k$ coordinate choices for a prime and $p-1$ nonzero
inertia maps into a chosen subgroup of order $p$. Thus the Dirichlet series for the
total weight is
\begin{align}
\label{eq:euler}
\prod_{q \in \cP(S)}\left( 1+k(p-1)q^{-s} \right).
\end{align}

\begin{lemma}
\label{lem:tuples}
For fixed $p,k,S$, there exists $c_{S,k,p} > 0$ such that, as $Y \to \infty$,
\begin{align*}
\sum_{P(\bm) \leq Y}w(\bm)
\sim c_{S,k,p}Y(\log Y)^{k-1}.
\end{align*}
There is also a constant $C_{k,p} > 0$, depending only on $k,p$, such that
the sum is at most $C_{k,p}Y(1+\log Y)^{k-1}$ for all finite sets $S$
and all $Y \geq 1$.
Replacing $S$ by $S\cup U$, for a fixed finite $U \subset \cP(S)$, multiplies the
asymptotic constant by $\prod_{q \in U}(1+k(p-1)/q)^{-1}$.
\end{lemma}

\begin{proof}
Compare \eqref{eq:euler} with
$\prod_{\psi\bmod p}L(s,\psi)^{k}$.
For $q \notin S$, their coefficients of $q^{-s}$ agree: $k\sum_{\psi}\psi(q)$
is $k(p-1)$ on $q \equiv 1\pmod{p}$ and zero elsewhere.
The ratio is an Euler product absolutely convergent for
$\bbReal(s) > 1/2$, apart from finitely many factors.
The principal character supplies pole order $k$; the other factors
are nonzero at one. The Ikehara--Delange theorem \cite[Theorem~III, pp.~235--236]{Delange}, applied to the Dirichlet series divided by $s$, gives the asymptotic
with positive constant.
Deleting Euler factors at $U$ gives the last assertion.
The uniform upper bound follows by bounding every sum by the sum
with $S = \varnothing$.
\end{proof}

We will also use the following consequence of the same theorem.
If $\left| a_{j} \right| \leq b_{j}$, $b_{j} \geq 0$, the series for $b_{j}$ has pole order
$k$, and that for $a_{j}$ has smaller integer pole order at one,
then, with analytic continuation along $\bbReal(s) = 1$,
\begin{align}
\label{eq:tauberian}
\sum_{j \leq Y}a_{j} = o\left( Y(\log Y)^{k-1} \right).
\end{align}
Apply the nonnegative-coefficient theorem to
$2b_{j}+\bbReal\left( a_{j} \right)$ and $2b_{j}+\Imag \left( a_{j} \right)$:
their leading terms agree with those of $2b_{j}$.
All applications below have the needed continuation from finite
products of Dirichlet $L$-functions and absolutely convergent Euler
products.

\begin{lemma}
\label{lem:sieves}
Suppose $\cQ \subset \cP(S)$ and
$\sum_{q \in \cQ}1/q = \infty$.
For each of the following conditions, the sum of $w(\bm)$ over
admissible tuples satisfying that condition and $P(\bm) \leq Y$ is
$o\left( Y(\log Y)^{k-1} \right)$ as $Y \to \infty$:
\begin{enumerate}
\item
\label{item:sieve-avoid}
$q \nmid P(\bm)$ for every $q \in \cQ$;
\item
\label{item:sieve-powers}
$k \geq 3$, and every $q \in \cQ$ dividing $m_{2}$ satisfies
$m_{1}/m_{3} \in \left( \bbF_{q}^{\times} \right)^{p}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix finite $U \subset \cQ$, and put $c = k(p-1)$.
For part~\ref{item:sieve-avoid}, Lemma~\ref{lem:tuples} gives the limiting proportion
$\prod_{q \in U}(1+c/q)^{-1}$.

For part~\ref{item:sieve-powers}, prescribe for each $q \in U$ its absence or its membership
in one coordinate. Write $m_{j} = c_{j}z_{j}$, with $c_{j}$ containing the
prescribed factors, and $Q = \prod_{q \in U}q$.
The remaining $z_{j}$ are asymptotically uniform in
$\left( (\bbZ/Q\bbZ)^{\times} \right)^{k}$.
Indeed, on inserting characters $\chi_{j}\bmod Q$, we find that the
twisted series factors, up to an absolutely convergent Euler product, as
\begin{align*}
\prod_{j = 1}^{k}\prod_{\psi\bmod p}L\left( s,\chi_{j}\psi \right).
\end{align*}
Since $(Q,p) = 1$, the pole order of the twisted series at $s = 1$
is at most the number of principal $\chi_{j}$, hence less than $k$
unless all $\chi_{j}$ are principal.
Equation~\eqref{eq:tauberian} and orthogonality prove uniformity.

At $q$, the weights are $1$ for absence and
$(p-1)/q$ for each coordinate: factor out the prescribed $q$
and replace $Y$ by $Y/q$.
These assignments are independent as $Y \to \infty$ with $U$ fixed.
Thus $\Pr\left( q \mid m_{2} \right) = (p-1)/(q+c)$.
When $q \mid m_{2}$, the ratio $m_{1}/m_{3}$ is uniform in
$\bbF_{q}^{\times}$, so it is a $p$-th power with probability $1/p$.
The Chinese remainder theorem \cite[I, (3.6)]{Neukirch} gives independence of these tests at the fixed primes.
The surviving proportion is therefore
\begin{align*}
\prod_{q \in U}
\left( 1-\frac{(p-1)^{2}}{p(q+c)} \right).
\end{align*}
Both products tend to zero as $U$ increases through $\cQ$.
First let $Y \to \infty$ with $U$ fixed, then enlarge $U$.
No error estimate uniform in a growing sieve set is needed.
\end{proof}

\section{Counting extensions with a fixed quotient field}
\label{sec:lifts}

Assume \eqref{eq:central-p}, with notation \eqref{eq:parameters}.
A marked extension is a continuous surjection $\phi:\GQ \to G$,
where $\GQ = \Gal\left( \overline{\bbQ}/\bbQ \right)$.
Each field has $|\Aut G|$ markings.
For a surjection $\pi:\GQ \to G/T$ admitting a surjective lift, let $L_{\pi}$
be the fixed field of the kernel of $\pi$, and let $N_{\pi}(X),M_{\pi}(X)$ count
all, respectively monogenic, surjective lifts of discriminant at most $X$.
Then
\begin{align}
\label{eq:sumfibres}
|\Aut G|N_{G}(X) = \sum_{\pi} N_{\pi}(X),\qquad
|\Aut G|M_{G}(X) = \sum_{\pi} M_{\pi}(X).
\end{align}
Let $S_{\pi}$ consist of the primes dividing $n=|G|$ or ramifying
in $L_{\pi}$, and put
\begin{align*}
R_{\pi} =
\prod_{\substack{q \mid \Delta_{L_{\pi}}\\q \nmid n}}q .
\end{align*}
For $q \mid R_{\pi}$, write $\bar{e}_{q}$ for the order of the inertia group at $q$ in $G/T$.
Define
\begin{align}
\label{eq:weights}
e_{q}^{*} = \begin{cases}\bar{e}_{q},&p \nmid \bar{e}_{q},\\
p\bar{e}_{q},&p \mid \bar{e}_{q},\end{cases}
\qquad W_{\pi} = \prod_{q \mid R_{\pi}}q^{\left( 1-1/e_{q}^{*} \right)/(1-1/p)}.
\end{align}
If $n > p$, let $e_{*}$ be the least divisor of $n$ greater than $p$ and put
\begin{align*}
\delta = \frac{1-1/e_{*}}{1-1/p}-1 > 0.
\end{align*}
For $n = p$, we have $G = T$ and set $\delta = 1$.

\begin{lemma}
\label{lem:twists}
Fix a continuous surjection $\pi:\GQ \to G/T$ admitting a surjective lift.
There exists a lift $\phi_{0}:\GQ \to G$ of $\pi$, not necessarily surjective,
that is unramified outside $S_{\pi}$.
Every continuous homomorphism lifting $\pi$ is uniquely $\phi_{0}\theta$ for
$\theta \in \Hom_{\rm cont}\left( \GQ,T \right)$.
For every such lift and every prime $q \notin S_{\pi}$ at which it is ramified,
the inertia group is a subgroup of order $p$ in $T$, and $q \equiv 1\pmod{p}$.
\end{lemma}

\begin{proof}
Two lifts differ by a $T$-valued homomorphism because $T$ is a
central subgroup of $G$.
The Kronecker--Weber theorem \cite[V, (1.10)]{Neukirch} identifies these characters with
$\bigoplus_{q}\Hom_{\rm cont}\left( \bbZ_{q}^{\times},T \right)$.
Outside $S_{\pi}$, inertia in a lift is central, so its decomposition
group, generated by inertia and a Frobenius lift, is abelian.
Local reciprocity \cite[V, (6.2)]{Neukirch} realises its inertia character as a map
$\bbZ_{q}^{\times} \to T$. Cancel these maps at the finitely many ramified
primes outside $S_{\pi}$ by a global character.
For $q \neq p$, a map $\bbZ_{q}^{\times} \to T$ has nontrivial image only
of order $p$, and only when $p \mid q-1$.
\end{proof}

For a twist and each subgroup $\lambda$ of order $p$ in $T$, put
\begin{align*}
m_{\lambda} = \prod_{\substack{q \notin S_{\pi}\\
\theta_{q}\left( \bbZ_{q}^{\times} \right) = \lambda}}q .
\end{align*}
Here $\theta_{q}$ is the restriction of the character $\theta
\in \Hom_{\rm cont}\left( \GQ,T \right)$ to the $q$-adic unit factor
$\bbZ_{q}^{\times}$ under the Kronecker--Weber identification in the proof of
Lemma~\ref{lem:twists}. So $\theta_{q}\left( \bbZ_{q}^{\times} \right)$ is the
image of this restriction.

This gives an admissible $b$-tuple indexed by the subgroups of order $p$ in $T$.
The number of characters giving this tuple is at most
\begin{align}
\label{eq:multiplicity}
|T|^{2\omega(n)+\omega\left( R_{\pi} \right)}
(p-1)^{\omega(P(\bm))}.
\end{align}
Each prime dividing $P(\bm)$ supplies $p-1$ maps onto its inertia group.
For $q \neq p$, every continuous homomorphism $\bbZ_{q}^{\times} \to T$ factors through
$(\bbZ/q\bbZ)^{\times}$, a cyclic group. There are therefore at most $|T|$
local choices at $q \mid R_{\pi}$. The group $\bbZ_{p}^{\times}$ is isomorphic
to $C_{p-1}\times\bbZ_{p}$ for odd $p$ and to $C_{2}\times\bbZ_{2}$ for $p = 2$,
so there are at most $|T|^{2}$ local choices at each prime dividing $n$.

For a surjective lift with field $K$,
\begin{align}
\label{eq:disc-lower}
\Delta_{K} \geq W_{\pi}^{d}P(\bm)^{d},\qquad
W_{\pi} \geq R_{\pi}^{1+\delta}.
\end{align}
For $q \mid P(\bm)$, ramification is tame and $e_{q} = p$, giving discriminant exponent $d$.
At $q \mid R_{\pi}$, the inertia group $I$ is cyclic.
If $p \mid \bar{e}_{q}$, its subgroup of order $p$ lies in $T\cap I$,
so $p\bar{e}_{q} \mid |I|$.
Thus $e_{q}^{*} \mid |I|$; since the quotient is ramified there,
$e_{q}^{*}$ is neither $1$ nor $p$.
The tame different exponent is $e_{q}-1$ \cite[III, (2.6)]{Neukirch}, giving both inequalities.

\begin{proposition}
\label{prop:fibrecounts}
For fixed $G$ satisfying \eqref{eq:central-p}, uniformly over all liftable
$\pi$ and all $X \geq 3$,
\begin{align}
\label{eq:majorant}
N_{\pi}(X) \ll_{G} \frac{|T|^{\omega\left( R_{\pi} \right)}}{W_{\pi}}X^{1/d}(\log X)^{b-1}.
\end{align}
For each fixed liftable $\pi$, as $X \to \infty$,
\begin{align}
\label{eq:lower}
N_{\pi}(X) \gg_{\pi} X^{1/d}(\log X)^{b-1}.
\end{align}
\end{proposition}

\begin{proof}
By \eqref{eq:disc-lower}, $P(\bm) \leq Y = X^{1/d}/W_{\pi}$.
If $Y < 1$, there are no lifts with $\Delta_{K} \leq X$. Otherwise
\eqref{eq:multiplicity} and Lemma~\ref{lem:tuples} give
\eqref{eq:majorant}, since $1+\log Y \ll_{G} \log X$.

For the lower bound choose a surjective lift $\phi_{1}:G_{\bbQ} \to G$ of
$\pi:G_{\bbQ} \to G/T$, and let $S_{1}$
contain the primes ramifying in $K_{\phi_{1}}=\overline{\bbQ}^{\ker\phi_{1}}$
(i.e., the field corresponding to the kernel of $\phi_{1}$ under the
Galois correspondence), and the prime divisors of $n$.
Twist only by characters trivial at the local unit factors in $S_{1}$.
Their abelian fields have ramification disjoint from that of
$K_{\phi_{1}}$, so the intersection is everywhere unramified over
$\bbQ$, hence trivial. The product representation is therefore onto
$G\times\theta\left( \GQ \right)$, and $\phi_{1}\theta$ is onto $G$.
For $q \mid P(\bm)$, the discriminant exponent is $d$, and the part of the discriminant supported on
$S_{1}$ is bounded by \eqref{eq:localbound}. Hence
$\Delta_{K_{\phi_{1}\theta}} \leq B\left( n,S_{1} \right)P(\bm)^{d}$.
The asymptotic in Lemma~\ref{lem:tuples} proves \eqref{eq:lower}.
Different twists give different markings.
\end{proof}

\section{Density zero for monogenic extensions with a fixed quotient field}
\label{sec:fibres}

Fix a liftable continuous surjection $\pi:G_{\bbQ} \to G/T$, where $T$ is
defined immediately after \eqref{eq:central-p}. Let $\phi:G_{\bbQ} \to G$ be a
continuous surjective lift of $\pi$ and let $K$ be the fixed field of $\ker\phi$.
By the Galois correspondence, $\phi$ induces an isomorphism $\Gal(K/\bbQ) \simeq G$.
Since $\phi$ lifts $\pi$, we have $K^{T} = L_{\pi}$. We write $L = L_{\pi}$ and
$S = S_{\pi}$.

We call the lift $\phi$ \emph{monogenic} if $K$ is monogenic.
Suppose that this is the case and write $\cO_{K} = \bbZ[\alpha]$.
For $g \in G\setminus\{1\}$, recall from Lemma~\ref{lem:difference} that
$A_{g} = \Nm_{K/\bbQ}(\alpha-g\alpha)$ and that the ideal $\fa_{g}$
defined at the start of Subsection~\ref{subsec:strategy} is generated
by $\alpha-g\alpha$. Hence $\Nm\left( \fa_{g} \right) = \left| A_{g} \right|$.
We shall show that
\begin{align}
\label{eq:norm-pattern}
\begin{cases}
\left| A_{g} \right| \in \cB(n,S), & g \notin T,\\
\left| A_{g} \right| = c_{g} m_{g}^{n/p},
\quad c_{g} \in \cB(n,S), & g \in T \setminus \{1\}.
\end{cases}
\end{align}
Recall that we defined $\cB(n,S)$ in \eqref{eq:boundedset}. We use $c_{g}$
instead of $c_{\langle g \rangle}$ when the meaning is clear and the subgroup is
cyclic. Otherwise, we will use $c_{H}$ when $H$ is a subgroup of $G$. We adopt
the same convention for $m_{g}$ and $m_{\langle g \rangle}$.

By Lemma~\ref{lem:twists}, the nontrivial inertia groups at primes
outside $S$ are subgroups of $T$ of order $p$. Hence if $g \notin T$,
then $\fa_{g}$ is supported above $S$. If $g \in T\setminus\{1\}$
and $q \notin S$, then $g$ belongs to the inertia group at a prime
above $q$ if and only if $q \mid m_{\langle g\rangle}$. In this case
ramification is tame and $e_{q} = p$, so Lemma~\ref{lem:difference}
gives $v_{q}\left( \left| A_{g} \right| \right) = n/p$.
The part of $\left| A_{g} \right|$ supported on $S$ belongs to
$\cB(n,S)$ by \eqref{eq:product} and \eqref{eq:localbound}.
By Lemma~\ref{lem:difference}, $\fa_{g}$ depends only on
$\langle g\rangle$, which justifies the notation $c_{\langle g\rangle}$.

Call $\pi$ \emph{exceptional} if $p = 2$, the Sylow $2$-subgroups of
$G$ are generalised quaternion, and $L_{\pi}$ is unramified outside $2$.

\begin{theorem}
\label{thm:fibres}
Let $G$ be a finite group of order greater than two satisfying
\eqref{eq:central-p}, and let $p$ be the smallest prime dividing $|G|$.
\begin{enumerate}
\item For each fixed nonexceptional liftable $\pi$, as $X \to \infty$,
\begin{align*}
M_{\pi}(X) = o_{\pi}\left( X^{1/d}(\log X)^{b-1} \right).
\end{align*}
\item If $p \geq 5$, every liftable $\pi$ has only finitely many monogenic lifts.
\item If $G$ is solvable, no liftable $\pi$ is exceptional.
\end{enumerate}
\end{theorem}

\subsection{Smallest prime at least five}

If $p \geq 5$, every prime dividing $P(\bm)$ belongs to the finite set
$\cA(n,p)$, by Proposition~\ref{prop:central}.
Thus $K$ is unramified outside $S \cup \cA(n,p)$.
The discriminant is therefore bounded, so Hermite's finiteness theorem \cite[III, (2.16)]{Neukirch} proves finiteness. In fact
\begin{align}
\label{eq:finitefibre}
M_{\pi}(X) \leq |T|^{2\omega(n)+\omega\left( R_{\pi} \right)+|\cA(n,p)|},
\end{align}
because each prime in $\cA(n,p)\setminus S$ has $1+(p-1)b = |T|$ choices,
including absence.

\subsection{At least two subgroups of order \texorpdfstring{$p$}{p} in \texorpdfstring{$T$}{T}}

Suppose $r \geq 2$, and choose independent $\sigma,\tau \in T$.
The subgroups of order $p$
$\langle \sigma \rangle$,
$\langle \tau \rangle$, and
$\langle \sigma\tau \rangle$ are distinct.
Let $\cQ$ be the primes outside $S$ splitting completely in
\begin{align*}
F_{S} = \bbQ\left( \zeta_{2n},q^{1/n}:q \in S \right).
\end{align*}
This is a finite Galois extension. Chebotarev's density theorem \cite[VII, (13.4)]{Neukirch} implies
$\sum_{\ell \in \cQ}1/\ell = \infty$.
At these primes, $-1$ and all elements of $\cB(n,S)$
are $n$-th powers modulo $\ell$.

If $\ell \in \cQ$ divides $m_{\tau}$, then $\tau$ lies in inertia
and Lemma~\ref{lem:congruences} gives
\begin{align*}
\left( m_{\sigma}/m_{\sigma\tau} \right)^{n/p} \equiv \pm c_{\sigma\tau}/c_{\sigma}\pmod{\ell},
\qquad c_{\sigma},c_{\sigma\tau} \in \cB(n,S).
\end{align*}
The right-hand side is an $n$-th power modulo $\ell$. Since
$n \mid \ell-1$, writing $m_{\sigma}/m_{\sigma\tau} = z^{j}$ for a generator
$z$ of $\bbF_{\ell}^{\times}$ gives $n \mid (n/p)j$.
Thus $p \mid j$, so $m_{\sigma}/m_{\sigma\tau} \in \left( \bbF_{\ell}^{\times} \right)^{p}$.
Lemma~\ref{lem:sieves}, part~\ref{item:sieve-powers}, with $k = b$, gives the
required bound after applying \eqref{eq:multiplicity}.

\subsection{\texorpdfstring{$T$}{T} of order \texorpdfstring{$p$}{p} and a nontrivial quotient}
\label{subsec:rankone}

Suppose $T = \langle\tau\rangle$ has order $p$, and $G \neq T$.
Then $b = 1$ and the tuple consists of a single squarefree integer $m$.

\emph{First possibility: some nontrivial inertia group meets $T$ trivially.}
Choose $1 \neq g \in I_{\fP}$, with $\fP \mid \ell$ of this type.
Then $\ell \in S$, $g \notin T$, and $\ell \mid A_{g}$.
Every conjugate of $I_{\fP}$ has order prime to $p$, since otherwise
it would contain an element of order $p$ and hence $T$. But
$g\tau$ has order divisible by $p$, so $\ell \nmid A_{g\tau}$.
We have $\left| A_{g} \right|,\left| A_{g\tau} \right| \in \cB(n,S)$ and $A_{g} \neq A_{g\tau}$.
By Lemma~\ref{lem:congruences}, every prime dividing $m$ divides one of the finitely
many possible nonzero integers $A_{g}-A_{g\tau}$. Thus there are only
finitely many possible $m$.

\emph{Second possibility: every nontrivial inertia group contains $T$,
and some $g \in I_{\fP}\setminus T$ has $p \nmid i_{\fP}(g)$.}
Put
\begin{align*}
\beta = \Nm_{K/L}(\alpha-g\alpha).
\end{align*}
For $\fl = \fP\cap L$, the relative extension is totally ramified
of degree $p$, so
$v_{\fl}(\beta) = i_{\fP}(g) \not\equiv 0\pmod{p}$.
Thus $\beta \notin L^{\times p}$.
The ideal $(\beta) = \Nm_{K/L}\left( \fa_{g} \right)$ is supported above $S$,
with exponents bounded in terms of $n$, by \eqref{eq:localbound}.
Only finitely many ideals can occur. For each principal ideal choose
one generator; multiply it by representatives for $\cO_{L}^{\times}/\left( \cO_{L}^{\times} \right)^{p}$, which is finite by
Dirichlet's unit theorem \cite[I, (7.4)]{Neukirch}.
We obtain a finite set $\Xi \subset L^{\times}\setminus L^{\times p}$
such that $\beta = \xi u^{p}$, with $\xi \in \Xi$, $u \in \cO_{L}^{\times}$.

For every prime $\ell \mid m$, the inertia group is $T$, and
$\fa_{g}$ is coprime to every prime above $\ell$.
The second congruence of
Lemma~\ref{lem:congruences} says that $\beta$, hence $\xi$, is a
$p$-th power modulo every prime of $L$ above $\ell$.
Since $\left[ L\left( \zeta_{p} \right):L \right]$ is prime to $p$, $\xi$ is not a $p$-th
power in $L\left( \zeta_{p} \right)$. In the Galois closure of
$L\left( \zeta_{p},\xi^{1/p} \right)/\bbQ$, there are Frobenius classes acting trivially
on $L\left( \zeta_{p} \right)$ but not on all conjugate $p$-th roots of $\xi$.
By Chebotarev's density theorem \cite[VII, (13.4)]{Neukirch}, the primes
with these Frobenius classes have positive Dirichlet density. Each
such prime $\ell \equiv 1\pmod{p}$ fails the $p$-th power condition
at some prime of $L$ above $\ell$.
Lemma~\ref{lem:sieves}, part~\ref{item:sieve-avoid}, applied to each $\xi \in \Xi$, proves $M_{\pi}(X) = o_{\pi}\left( X^{1/d} \right)$.

To deal with the remaining case, we use the following result on wild ramification.

\begin{lemma}
\label{lem:break}
Let $\ell$ be a rational prime and let $E/\bbQ_{\ell}$ be a finite Galois
extension with inertia group $I = G_{1} \neq 1$, where the $G_{j}$ are the lower
ramification groups. For $g \in I\setminus\{1\}$, let $i(g)$ be the valuation of $g\pi-\pi$,
where $\pi$ is a uniformiser of $E$ and has valuation one.
Let $u \geq 1$ be the largest integer for which $G_{u} = I$. Then
\begin{align*}
i(g) \equiv u+1\pmod{\ell}\quad(g \in I\setminus\{1\}),\qquad
u \leq \frac{\ell}{\ell-1}.
\end{align*}
If $\ell = 2$, $I$ is a cyclic group of order at least four, and
$\Gal\left( E/\bbQ_{\ell} \right)$ is abelian, then $u = 2$.
\end{lemma}

\begin{proof}
For a totally wildly ramified Galois extension, the positive lower
breaks are congruent modulo the residue characteristic
\cite[IV, \S2, Proposition 11]{Serre}. Apply this over the maximal
unramified subfield. It gives the congruence for $i(g)-1$.

Put $J = G_{u+1}$. The quotient group $I/J$ is elementary abelian.
Choose $J' \supseteq J$ of index $\ell$ in $I$.
The degree-$\ell$ cyclic extension over the maximal unramified
subfield corresponding to $J'$ has its single break at $u$, by
compatibility of upper ramification with quotients \cite[II, (10.9)]{Neukirch}.
Its different exponent is $(\ell-1)(u+1)$, but is at most
$2\ell-1$, since the base is unramified over $\bbQ_{\ell}$.
This proves the bound on $u$.

For the last assertion, local reciprocity \cite[V, (6.2)]{Neukirch} maps $\bbZ_{2}^{\times}$ onto $I$
and $1+4\bbZ_{2}$ onto the upper ramification group $G^{2}$.
Since $\bbZ_{2}^{\times} = \{\pm1\}\times\left( 1+4\bbZ_{2} \right)$, a proper image of
$1+4\bbZ_{2}$ would lie in the maximal subgroup of the cyclic group $I$;
the image of $-1$, of order at most two, also lies there.
That contradicts surjectivity onto $I$.
Thus $G^{2} = I$, giving $u \geq 2$, and the preceding bound gives equality.
\end{proof}

If neither possibility holds, choose inertia $I \supsetneq T$;
such a group exists because $L \neq \bbQ$ must ramify at a finite prime \cite[III, (2.18)]{Neukirch}.
Every element of $I\setminus G_{1}$ has ramification number one.
The assumed failure of the second possibility implies
$I = T\cup G_{1}$. A group is not the union of two proper subgroups;
hence $I = G_{1}$, a group of residue-characteristic power order.
Because it contains $T$, the residue characteristic is $p$.
Lemma~\ref{lem:break} and $p \mid i(g)$ for $g \in I\setminus T$
force $p = 2$ and $u = 1$.
The same reasoning at every prime ramified in $L$ shows that $L$
is unramified outside two.

A Sylow $2$-subgroup of $G$ has a unique involution, so it is cyclic
or generalised quaternion \cite[Chapter~5, Theorem~4.10(ii)]{Gorenstein}.
If it were cyclic, $I$ would be a cyclic group of order at least four.
The group $N_{G}(I)/C_{G}(I)$ embeds in the $2$-group $\Aut(I)$.
Recall that, for a subgroup $H$ of a group $G$, we denote by $N_{G}(H)$ and
$C_{G}(H)$ the normaliser and centraliser of $H$ in $G$, respectively.
A Sylow $2$-subgroup of $N_{G}(I)$ containing $I$ is cyclic and
centralises $I$, so this quotient also has odd order and is trivial.
The decomposition group therefore centralises $I$, and, being generated
by $I$ and a Frobenius lift, is abelian.
The last assertion of Lemma~\ref{lem:break} contradicts $u = 1$.
Hence the Sylow $2$-subgroups of $G$ are generalised quaternion,
so $\pi$ is exceptional.

\begin{lemma}
\label{lem:noexception}
There is no exceptional liftable $\pi$ if $G$ is a solvable group.
\end{lemma}

\begin{proof}
If $p = 2$, complex conjugation in a $G$-field lies in $T$;
thus $L_{\pi}$ is totally real.
For an exceptional $\pi$, $T = C_{2}$, and a Sylow $2$-subgroup of
$G/T$ is dihedral of order at least four. Its cyclic quotients have
order at most two.

We show that every solvable quotient $J$ of $G/T$ has order at most two.
Write $J \supseteq J' \supseteq J'' \supseteq \cdots$ for the derived series
of $J$, where $J' = [J,J]$, $J'' = [J',J']$, and so on.
The abelianisation $J/J'$ of $J$ is the Galois group of a totally real abelian field unramified
outside two, hence is a cyclic $2$-group by the Kronecker--Weber theorem \cite[V, (1.10)]{Neukirch}.
Since it is a quotient of a Sylow $2$-subgroup of $G/T$, its order is at most two.
If $J \neq 1$, solvability makes it exactly $C_{2}$, with fixed field
$\bbQ\left( \sqrt{2} \right)$.
The extension corresponding to $J/J''$ is abelian over
$\bbQ\left( \sqrt{2} \right)$, unramified outside its unique prime above two and at
infinity. This quadratic field has class number one; its relevant ray
class groups \cite[VI, (6.1) and (6.6)]{Neukirch} are quotients of local unit groups of $2$-power order.
Thus $J/J''$ is a $2$-group with cyclic abelianisation, hence cyclic
by the Burnside basis theorem \cite[Proposition~(3.9.1)]{NSW}. It follows that $J' = J''$;
solvability gives $J' = 1$ and $J = C_{2}$.
If $G$ were a solvable group, take $J = G/T$, contradicting its Sylow subgroup
of order at least four.
\end{proof}

\subsection{The remaining prime-degree case}

Only $G = C_{3}$ remains: $G = C_{p}$ for $p \geq 5$ was covered by finiteness,
and $C_{2}$ is excluded from the programme.

\begin{proposition}
\label{prop:cubic}
$M_{C_{3}}(X) = o\left( X^{1/2} \right)$.
\end{proposition}

\begin{proof}
The cubic index form, in a suitable integral basis of $\cO_{K}/\bbZ$, is
\begin{align*}
F_{A,B}(u,v) = Au^{3}+Bu^{2}v+(B-3A)uv^{2}-Av^{3},\qquad
\Disc(K) = \left( B^{2}-3AB+9A^{2} \right)^{2}.
\end{align*}
Indeed $\cO_{K}/\bbZ$ is a torsion-free rank-one module over the principal
ideal domain $\bbZ\left[ \zeta_{3} \right]$; its Galois generator has matrix
$(u,v) \mapsto (-u-v,u)$.
Invariance of the signed index form gives the displayed coefficients.
The Delone--Faddeev correspondence \cite[Theorem~9]{BS} makes a fixed pair
$(A,B)$ determine at most one field.
Monogenicity requires that the form represent one.

Put $R = X^{1/4}$. The relevant pairs lie in the ellipse
$B^{2}-3AB+9A^{2} \leq R^{2}$, containing $cR^{2}+O(R)$ lattice points.
At any prime $q \equiv 1\pmod{3}$, diagonalise the order-three action.
The invariant cubic becomes $c_{1}U^{3}+c_{2}V^{3}$, with an invertible
linear change from the coefficient pair $(A,B)$.
If exactly one coefficient is zero and the other is a noncube,
the form cannot represent one. This excludes $4(q-1)/3$ pairs modulo $q$.

For a fixed finite set $U$ of such primes, lattice-point
equidistribution and the Chinese remainder theorem \cite[I, (3.6)]{Neukirch} give the surviving
proportion
\begin{align*}
\prod_{q \in U}
\left( 1-\frac{4(q-1)}{3q^{2}} \right).
\end{align*}
The reciprocal sum of these primes diverges \cite[VII, (13.2)]{Neukirch}, so these products tend
to zero. Let $R \to \infty$ first, then enlarge $U$.
There are $o\left( R^{2} \right) = o\left( X^{1/2} \right)$ possible pairs.
\end{proof}

Together with the previous subsections this proves the fibrewise
assertion of Theorem~\ref{thm:fibres}; Lemma~\ref{lem:noexception}
proves its final assertion.

\section{Density zero for abelian, dicyclic and certain nilpotent groups}
\label{sec:global}

The bound \eqref{eq:majorant} leads to the following summability condition:
\begin{align}
\label{eq:summability}
\sum_{\pi\ {\rm liftable}}
\frac{|T|^{\omega\left( R_{\pi} \right)}}{W_{\pi}} < \infty .
\end{align}

\begin{theorem}
\label{thm:criterion}
Assume \eqref{eq:central-p}, at least one $G$-extension exists,
no liftable $\pi$ is exceptional, and \eqref{eq:summability} holds.
Then
\begin{align*}
N_{G}(X) \asymp_{G} X^{1/d}(\log X)^{b-1},\qquad
M_{G}(X) = o_{G}\left( X^{1/d}(\log X)^{b-1} \right).
\end{align*}
\end{theorem}

\begin{proof}
The upper bound for $N_{G}$ follows by summing \eqref{eq:majorant};
one fixed fibre gives the lower bound \eqref{eq:lower}.
For the monogenic count, given $\varepsilon > 0$, choose a finite set
$J$ of liftable $\pi$ such that the sum in \eqref{eq:summability}
over $\pi \notin J$ is less than $\varepsilon$ divided by the implied
constant in \eqref{eq:majorant}. Put $H(X) = X^{1/d}(\log X)^{b-1}$.
By \eqref{eq:sumfibres} and \eqref{eq:majorant},
\begin{align*}
|\Aut G|M_{G}(X) \leq \sum_{\pi \in J}M_{\pi}(X)+\varepsilon H(X).
\end{align*}
The finite sum is $o(H(X))$ by Theorem~\ref{thm:fibres}.
Divide by $H(X)$, take the upper limit, then let $\varepsilon \to 0$.
\end{proof}

Finiteness in each fixed fibre alone does not control the total
contribution from fibres outside a fixed finite set.

Define
\begin{align*}
Q_{G}(Y) = \#\left\{ \pi:\pi\text{ liftable},\ R_{\pi} \leq Y \right\}.
\end{align*}
By $W_{\pi} \geq R_{\pi}^{1+\delta}$, partial summation shows that
\begin{align}
\label{eq:radcriterion}
Q_{G}(Y) \ll Y^{1+\delta-\eta}\quad\text{for some }\eta > 0
\quad \Longrightarrow \quad\eqref{eq:summability}.
\end{align}
Indeed $|T|^{\omega(R)} \ll_{\varepsilon} R^{\varepsilon}$, and the
resulting integral converges for $\varepsilon < \eta$.

\subsection{Nilpotent quotients}

\begin{lemma}
\label{lem:nilpotent}
For a finite nilpotent group $H$ and a finite set $\Sigma$ of primes,
there are at most $|H|^{|\Sigma|+1}$ continuous homomorphisms
$\GQ \to H$ unramified outside $\Sigma$ and infinity.
\end{lemma}

\begin{proof}
For a Sylow $\ell$-subgroup $H_{\ell}$, the maximal pro-$\ell$
Galois group unramified outside $\Sigma$ and infinity has generator
rank equal to the dimension of its $C_{\ell}$-character space, by
the pro-$\ell$ Burnside basis theorem \cite[Proposition~(3.9.1)]{NSW}.
The Kronecker--Weber theorem \cite[V, (1.10)]{Neukirch} bounds that dimension by $|\Sigma|+1$:
each prime contributes at most one to the dimension, except that
the prime two contributes at most two when $\ell = 2$.
A homomorphism to $H_{\ell}$ is determined by images of generators.
Multiply the bounds over the Sylow factors of $H$.
\end{proof}

If $G/T$ is a nilpotent group, the number of liftable $\pi$ with $R_{\pi} = R$ is
$O_{G}\left( |G/T|^{\omega(R)} \right)$.
Consequently \eqref{eq:summability} follows from
\begin{align*}
\sum_{R}\frac{n^{\omega(R)}\mu^{2}(R)}{R^{1+\delta}} < \infty,
\end{align*}
where $\mu$ is the M\"obius function.
This proves Theorem~\ref{thm:main} for nilpotent groups $G$, since
$G$ is a central extension of $G/T$.

\subsection{An odd dihedral factor}

Suppose $G/T \leq D_{m}\times H$, with $m$ odd and $H$ a nilpotent group.
If its projection lies in the rotation subgroup $C_{m}$, then
$G/T$ is a nilpotent group, and the previous argument applies.
Otherwise the projection to $D_{m}/C_{m}$ is onto; thus $p = 2$.

For each $\pi$, let $D_{\pi}$ be the discriminant of the quadratic field
corresponding to the projection onto $D_{m}/C_{m}$. Write $D = D_{\pi}$,
so that $\bbQ\left( \sqrt{D} \right) \subseteq L_{\pi}$, and put
\begin{align*}
r(D) = \prod_{\substack{q \mid D\\q \nmid n}}q,\qquad
R' = R'_{\pi} = R_{\pi}/r(D).
\end{align*}
For $q \mid r(D)$, we have $2 \mid \bar{e}_{q}$. Therefore
$e_{q}^{*} \geq 4$, so the exponent of $q$ in $W_{\pi}$ is at least $3/2$.
For $q \mid R'$, this exponent is at least $1+\delta$. Hence
\begin{align}
\label{eq:dihedral-weight}
W_{\pi} \geq r(D)^{3/2}\left( R' \right)^{1+\delta}.
\end{align}

Fix $D,R'$, and let $\Sigma$ consist of the prime divisors of $nDR'$.
The $H$-component of $\pi$ has at most $|H|^{|\Sigma|+1}$
possibilities by Lemma~\ref{lem:nilpotent}.
Its dihedral component restricts over $\bbQ\left( \sqrt{D} \right)$ to a $C_{m}$-valued
character unramified outside the primes above $\Sigma$.
The ray class field correspondence \cite[VI, (6.1) and (6.6)]{Neukirch} bounds the number of these characters by
\begin{align*}
\left| \bbCl_{\bbQ\left( \sqrt{D} \right)}[m] \right|\,m^{6|\Sigma|},
\end{align*}
where $\bbCl_{\bbQ\left( \sqrt{D} \right)}[m]$ is the $m$-torsion subgroup
of the ideal class group.
Each completion has degree at most two over $\bbQ_{\ell}$; its unit group
is a finite cyclic group times a
free $\bbZ_{\ell}$-module of rank at most two.
It therefore has at most $m^{3}$ homomorphisms to $C_{m}$.
There are at most two primes over each $\ell \in \Sigma$, and infinity
contributes nothing since $m$ is odd.
Once the restriction is fixed, the value of the dihedral component on one
element outside $\Gal\left( \overline{\bbQ}/\bbQ\left( \sqrt{D} \right) \right)$ supplies at most $m$ further choices.
Thus, for some $C_{G},B_{G}$,
\begin{align}
\label{eq:quotient-count}
\#\left\{ \pi:D_{\pi} = D,\ R'_{\pi} = R' \right\}
\leq C_{G}B_{G}^{\omega(|D|)+\omega\left( R' \right)}\left| \bbCl_{\bbQ\left( \sqrt{D} \right)}[m] \right|.
\end{align}

Frei--Widmer \cite[Theorem 1.1, first moment]{FW} give, for fixed $m \geq 1$,
\begin{align}
\label{eq:FW}
\sum_{\substack{D\ {\rm fundamental}\\|D| \leq Y}}
\left| \bbCl_{\bbQ\left( \sqrt{D} \right)}[m] \right| \ll_{m,\theta_{m}} Y^{3/2-\theta_{m}}
\quad\text{for any }0 < \theta_{m} < 1/(m+2).
\end{align}
For $m = 3$, the Davenport--Heilbronn theorem \cite[Theorem~3]{DH} gives the stronger bound $O(Y)$.

Combine \eqref{eq:dihedral-weight} and \eqref{eq:quotient-count}.
Since $r(D) \gg_{G} |D|$ and $C^{\omega(|D|)} \ll_{C,\varepsilon}|D|^{\varepsilon}$,
the sum in \eqref{eq:summability} is bounded by a constant times
\begin{align*}
\left( \sum_{D\ {\rm fundamental}}
\frac{\left| \bbCl_{\bbQ\left( \sqrt{D} \right)}[m] \right|}{|D|^{3/2-\varepsilon}} \right)
\left( \sum_{R' \geq 1}
\frac{\mu^{2}\left( R' \right)C^{\omega\left( R' \right)}}{\left( R' \right)^{1+\delta}} \right).
\end{align*}
The second factor is a convergent Euler product; the first converges
by \eqref{eq:FW} and partial summation when $\varepsilon < \theta_{m}$.

The group $G$ is solvable: it is a central extension of a subgroup of
the solvable group $D_{m}\times H$.
By Shafarevich's theorem \cite[Theorem~(9.6.1)]{NSW}, every finite
solvable group, in particular $G$, occurs as a Galois group over $\bbQ$.
Lemma~\ref{lem:noexception} excludes exceptional quotients.
Theorem~\ref{thm:criterion} now proves Theorem~\ref{thm:main}.

\subsection{Consequences and examples}

\begin{corollary}
\label{cor:families}
For every group $G$ of order greater than two in the following families,
$M_{G}(X) = o\left( N_{G}(X) \right)$ as $X \to \infty$:
\begin{enumerate}
\item abelian groups;
\item nilpotent groups satisfying \eqref{eq:central-p}, including all generalised
quaternion $2$-groups and the Hamiltonian groups $Q_{8}\times C_{2}^{j}\times A$,
where $A$ is an abelian group of odd order;
\item dicyclic groups $\Dic_{k}$, $k \geq 2$, and $\Dic_{k}\times A$,
where $A$ is a nilpotent group of odd order;
\item $C_{m}\rtimes C_{2^{j}}$, with $m$ odd, $j \geq 2$, and the inversion action.
\end{enumerate}
\end{corollary}

\begin{proof}
The first two assertions follow directly from Theorem~\ref{thm:main}.
For the third assertion, the unique involution of $\Dic_{k}$ is $x^{k}$,
and its quotient by that involution is $D_{k}$. Writing $k = 2^{i}m$, $m$ odd, embeds $D_{k}$ in
$D_{m}\times D_{2^{i}}$; omit the second factor when $i = 0$.
The same applies after taking the product with $A$.

For the last assertion the unique involution is $c^{2^{j-1}}$,
where $c$ generates $C_{2^{j}}$.
Writing $\bar{c}$ for the image of $c$ in the quotient, we embed the quotient
in $D_{m}\times C_{2^{j-1}}$ via
$x\bar{c}^{i} \mapsto \left( xs^{i},\bar{c}^{i} \right)$, where $x \in C_{m}$ and $s$ is a reflection.
Apply Theorem~\ref{thm:main}.
\end{proof}

For example, $C_{3}\rtimes C_{4} = \Dic_{3}$ has $d = 6$, $b = 1$.
Thus $N_{G}(X) \asymp X^{1/6}$ and $M_{G}(X) = o\left( X^{1/6} \right)$.
Another example is the nonabelian group of odd order
$\left\langle x,y:x^{p^{2}} = y^{p^{2}} = 1,\ yxy^{-1} = x^{1+p} \right\rangle$,
whose elements of order $p$ are central.

\section{Density zero for \texorpdfstring{$S_{3}$}{S3}-extensions}
\label{sec:s3}
This section proves the first assertion of Theorem~\ref{thm:other}.
Condition \eqref{eq:central-p} fails for $S_{3}$, so Theorem~\ref{thm:main} does
not apply. Instead, relative quadratic differents give products
of differences among the six conjugates.

Write
\begin{align*}
G = \left\langle \sigma,\tau:\sigma^{3} = \tau^{2} = 1,\
\tau\sigma\tau = \sigma^{-1} \right\rangle,\qquad
F = K^{\langle\sigma\rangle},\quad E = K^{\langle\tau\rangle}.
\end{align*}
Let $D = \Disc(F)$, a fundamental discriminant.
The conductor--discriminant formula \cite[VII, (11.8) and (11.9)]{Neukirch} gives an integer $f \geq 1$ with
\begin{align}
\label{eq:s3discs}
\Disc(E) = Df^{2},\qquad \Disc(K) = D^{3}f^{4} .
\end{align}
A prime dividing $f$ is totally ramified in $E$.
These properties of $f$, including the wild possibilities
at three, are described in \cite[p.~462 and Theorem~3.7]{CohenMorra} and \cite[Section~2, pp.~777--778]{ST}.

Suppose $\cO_{K} = \bbZ[\alpha]$, and, with indices modulo three, put
\begin{align*}
x_{i} = \sigma^{i}\alpha,\quad y_{i} = \sigma^{i}\tau\alpha,\quad
W_{j} = \prod_{i}\left( x_{i}-y_{i+j} \right),
\end{align*}
\begin{align*}
V_{x} = \left( x_{0}-x_{1} \right)\left( x_{1}-x_{2} \right)\left( x_{2}-x_{0} \right),\qquad
V_{y} = \left( y_{0}-y_{1} \right)\left( y_{1}-y_{2} \right)\left( y_{2}-y_{0} \right).
\end{align*}
For an involution $t$, absolute monogenicity implies
$\cO_{K} = \cO_{K^{\langle t\rangle}}[\alpha]$.
The relative quadratic different is therefore $\fa_{t}$.
Taking norms and using \eqref{eq:s3discs} gives
\begin{align*}
\Nm\left( \fa_{t} \right) = \left| A_{t} \right| = |D|.
\end{align*}
Each $W_{j}$ lies in $F$ and is negated by a reflection, so
\begin{align}
\label{eq:s3products}
W_{j} = \varepsilon_{j}\sqrt{D}\quad\left( \varepsilon_{j} = \pm1 \right),
\qquad V_{x}V_{y} = \pm f^{2}.
\end{align}
For the last equality, partition the fifteen root differences into
the six within-triple and nine cross-triple differences and compare
discriminants.

We call a generator \emph{equal-sign} when $W_{0} = W_{1} = W_{2}$,
and \emph{mixed-sign} otherwise. A field admitting generators of both
types may contribute to both upper bounds.

\subsection{Equal-sign generators}
\label{subsec:s3-equal}

\begin{lemma}
\label{lem:mobius}
If $W_{1} = W_{2}$, the three pairs $x_{i} \leftrightarrow y_{i}$ are interchanged
by a fractional-linear involution in $\mathrm{PGL}_{2}(\bbZ)$.
\end{lemma}

\begin{proof}
The matrix with rows $\left( x_{i}y_{i},x_{i}+y_{i},1 \right)$ has determinant $W_{2}-W_{1} = 0$.
Its rank is two: rank one would make all pairs have the same sum
and product, contrary to six distinct roots.
Its kernel yields the unique involution
$T(z) = (az+b)/(cz-a)$, with $a^{2}+bc \neq 0$.
The matching is Galois-invariant, so uniqueness makes $T$ rational.
Take primitive integers $a,b,c$ and put $\eta = a^{2}+bc$.
Then
\begin{align*}
(c\alpha-a)(c\tau\alpha-a) = \eta,\qquad
\Nm_{K/\bbQ}(c\alpha-a) = \eta^{3}.
\end{align*}
Suppose a prime $q$ divides $\eta$.
If $q \mid c$, then $q \mid a$, $q \nmid b$, and integrality of
$T(\alpha)$ is impossible.
Otherwise there is a unique prime $\fp_{0} \mid q$ with
$\alpha \equiv a/c\pmod{\fp_{0}}$; existence follows from the
norm equation and uniqueness from $\cO_{K} = \bbZ[\alpha]$.
Its residue degree is one.
At every other prime above $q$ the denominator is a unit and the reduced
fractional map is constant $a/c$. Hence $\tau$ sends each such
prime to $\fp_{0}$, so there are at most two primes over $q$.
Since $K/\bbQ$ is Galois, every prime above $q$ has residue degree one and ramification index
at least three.
Choose an integer $v \equiv a/c\pmod{q}$.
Since $\fp_{0} = (q,\alpha-v)$, its localisation has
$v_{\fp_{0}}(\alpha-v) = 1$.
Thus $c\alpha-a$ has valuation one there and is a unit at all other
primes above $q$. Its norm has $q$-valuation one, contradicting
its being $\eta^{3}$. Therefore $\eta = \pm1$.
\end{proof}

For equal signs, Lemma~\ref{lem:mobius} applies to all three reflection matchings.
Their maps give an $S_{3}$ subgroup of $\mathrm{PGL}_{2}(\bbZ)$.
It is integrally conjugate to the subgroup generated by
$z \mapsto 1/z$ and $z \mapsto -1-z$.
Indeed an order-three lift makes $\bbZ^{2}$ a rank-one module over
$\bbZ\left[ \zeta_{3} \right]$, which is a principal ideal domain; an inverting
involution is conjugation multiplied by a unit. Changing the module
generator absorbs that unit up to sign.

Apply the resulting unimodular substitution to the homogenised
minimal polynomial of $\alpha$. Invariance under the two generators
then gives
\begin{align}
\label{eq:binarysextic}
H(r,s) = A\left( r^{2}+rs+s^{2} \right)^{3}+Br^{2}s^{2}(r+s)^{2},\qquad A,B \in \bbZ.
\end{align}
There is no negative reflection character: an anti-invariant sextic
would vanish on a rational reflection eigenline and would be reducible.
The form is primitive and irreducible and satisfies $\Disc(H) = \Disc(K)$.
Computation gives
\begin{align}
\label{eq:binarydisc}
\Disc(H) = -A^{3}B^{4}(27A+4B)^{3}.
\end{align}
One way to check the formula is to set $z = x+x^{-1}$ and $\lambda = B/A$.
Then $H(x,1)/\left( Ax^{3} \right) = (z+1)^{3}+\lambda(z+2) = g(z)$, and
\begin{align*}
\Disc(g) = -\lambda^{2}(27+4\lambda),\quad
\Disc\left( x^{3}g\left( x+x^{-1} \right) \right) = g(2)g(-2)\Disc(g)^{2}.
\end{align*}
This proves \eqref{eq:binarydisc}, first for $A \neq 0$ and hence
as a polynomial identity.

Each pair $(A,B)$ determines at most one field.
Ignoring the condition that $H$ represent one, we show that the number of pairs with
\begin{align*}
0 < |A|^{3}|B|^{4}|27A+4B|^{3} \leq X
\end{align*}
is $O\left( X^{1/5} \right)$.
To see this, take the least absolute value $V \geq 1$ of the three
linear forms $A,B,27A+4B$, and let $U$ be the largest absolute value
of the three forms.
The absolute values of the two forms other than the least are comparable to $U$, with constants independent
of the pair. Thus
\begin{align*}
V^{j}U^{10-j} \ll X,\qquad V \ll U,
\end{align*}
where $j = 4$ if $B$ is the chosen least form and $j = 3$ otherwise.
The coordinate changes have bounded nonzero determinant, so for a
fixed value of the least form there are
$O\left( \left( X/V^{j} \right)^{1/(10-j)}+1 \right)$ choices.
Sum over $V \ll X^{1/10}$.
Since $j/(10-j) < 1$, each resulting sum is $O\left( X^{1/5} \right)$.
This bounds all equal-sign fields.

\subsection{Mixed-sign generators}
\label{subsec:s3-mixed}

After relabelling, $W_{0} = -W_{1} = -W_{2}$.
Normalise the $x$-triple in $\mathbb{P}^{1}(K)$ to
$(\infty,0,1)$, and write the $y$-triple as $(u,v,w)$.
Homogeneous brackets show that the cross-products become
$v(w-1),w(u-1),u(v-1)$.
These equalities imply
\begin{align*}
u = \frac{w}{1+w-v},\qquad
\Phi(v,w) = (1-w)v^{2}+\left( w^{2}+w-1 \right)v-w = 0.
\end{align*}
All denominators used here are nonzero because the six points are distinct.
Set $z = w-v$. Substitution gives
\begin{align*}
t = \frac{w(v-1)}{(w-v)^{3}} = \frac{W_{0}^{2}}{V_{x}V_{y}}
= \pm D/f^{2},\qquad
tz^{3}+2tz^{2}+z+1 = 0.
\end{align*}
The last identity follows from
$\Phi = w(v-1)(w-v+2)+(w-v)(w-v+1)$;
the formula for $t$ is obtained by substituting $u = w/(1+w-v)$
in the bracket products and reducing modulo $\Phi$.

Renormalising after $\sigma,\tau$ gives
\begin{align*}
\sigma(v,w) = ((w-1)/w,(v-1)/w),\qquad
\tau(v,w) = (1-w,1-v).
\end{align*}
Hence $\tau(z) = z$ and $\sigma(z) = -z/w$.
If $z$ were rational, then $w = -1$ and $v = 2$, contradicting
$\Phi(2,-1) = 7$. Thus $\bbQ(z) = E$.
The discriminant of the displayed cubic is
$-t\left( 32t^{2}-13t+4 \right)$. Since $32t^{2}-13t+4 > 0$ and the discriminant
has the same sign as $D$, we have $t = -D/f^{2}$ and
\begin{align}
\label{eq:mixedcubic}
Dz^{3}+2Dz^{2}-f^{2}z-f^{2} = 0.
\end{align}

If an odd prime $q \mid f$, divide this polynomial by $q^{v_{q}(D)}$.
Its reduction is a unit times $X^{2}(X+2)$, with simple root $-2$.
Hensel's lemma \cite[II, (4.6)]{Neukirch} gives a root in $\bbQ_{q}$, contradicting total ramification
of $q$ in $E$.
At two, inertia in an $S_{3}$-extension is $1,C_{2}$, or $C_{3}$:
normal wild $2$-inertia rules out $S_{3}$.
Only tame $C_{3}$-inertia contributes to $f$, with conductor exponent one.
Consequently
\begin{align*}
f \in \{1,2\}.
\end{align*}

The lattice
\begin{align*}
\bbZ+\bbZ(Dz)+\bbZ\left( D\left( z^{2}+2z \right) \right) \subset E
\end{align*}
is an order. For $\beta_{1} = Dz$, $\beta_{2} = D\left( z^{2}+2z \right)$, equation
\eqref{eq:mixedcubic} gives
\begin{align*}
\beta_{1}^{2} = D\beta_{2}-2D\beta_{1},\qquad
\beta_{1}\beta_{2} = f^{2}\beta_{1}+Df^{2},
\end{align*}
\begin{align*}
\beta_{2}^{2} = f^{2}\beta_{2}+f^{2}\beta_{1}+2Df^{2}.
\end{align*}
Its discriminant is $Df^{2}\left( 32D^{2}+13Df^{2}+4f^{4} \right)$.
Let $Z$ be the index of this order in $\cO_{E}$. By \eqref{eq:s3discs},
\begin{align*}
Z^{2} = 32D^{2}+13Df^{2}+4f^{4},\qquad
\left( 64D+13f^{2} \right)^{2}-2(8Z)^{2} = -343f^{4}.
\end{align*}
For $f = 1,2$, this is a fixed-norm equation in $\bbZ\left[ \sqrt{2} \right]$.
There are finitely many possible principal ideals; within each,
solutions differ by powers of the norm-one unit $3+2\sqrt{2}$.
The bound $|D|^{3}f^{4} \leq X$ bounds both real embeddings by
$O\left( X^{1/3}+1 \right)$, hence permits only $O(\log(2X))$ such powers.
For each pair $(D,f)$, equation~\eqref{eq:mixedcubic}
determines $E$, and its normal closure determines $K$.
Thus mixed-sign fields contribute $O(\log(2X))$.

Combining the two types proves $M_{S_{3}}(X) \ll X^{1/5}$.
The asymptotic of Bhargava--Wood \cite{BW} (see also \cite[Theorem~3]{ST}) is of order $X^{1/3}$,
so the ratio tends to zero.
Grossman--Kim \cite[Theorem~1.3]{GK} give an infinite family of
monogenic $S_{3}$-fields.

\section{Density zero for \texorpdfstring{$D_{4}$}{D4}-extensions and restrictions for other even dihedral groups}
\label{sec:dihedral}

Let $m \geq 2$ be even and let $K/\bbQ$ have group $D_{m}$.
Set
\begin{align*}
F = K^{\langle r\rangle},\quad D = \Disc(F),\quad
t_{0} = s,\ t_{1} = rs,\quad E_{j} = K^{\left\langle t_{j} \right\rangle}.
\end{align*}
Let $\bbReg_{D_{m}}$ denote the regular character of $D_{m}$ and
$\chi_{F}$ the quadratic character of $D_{m}$ with kernel $\langle r\rangle$.
For a subgroup $H$ of $D_{m}$, let $\Ind_{H}^{D_{m}}1$ denote the character
of $D_{m}$ induced from the trivial character of $H$.
The permutation-character identity
\begin{align*}
\bbReg_{D_{m}}
= \Ind_{\left \langle t_{0} \right \rangle}^{D_{m}}1+
\Ind_{\left \langle t_{1} \right \rangle}^{D_{m}}1+\chi_{F}-1
\end{align*}
holds at the identity, at rotations, and at the two reflection classes.
The conductor--discriminant formula \cite[VII, (11.8) and (11.9)]{Neukirch} therefore gives, including at wild primes,
\begin{align}
\label{eq:dihedral-disc}
\Delta_{K} = |D|\Delta_{E_{0}}\Delta_{E_{1}}.
\end{align}
If $\cO_{K} = \bbZ[\alpha]$, put $x_{i} = r^{i}\alpha$, $y_{i} = r^{i}s\alpha$, and
$W_{j} = \prod_{i = 0}^{m-1}\left( x_{i}-y_{i+j} \right)$.
Rotation fixes $W_{j}$ and a reflection multiplies it by $(-1)^{m} = 1$.
Thus $W_{j} \in \bbZ\setminus\{0\}$.
For $j = 0,1$, the relative different of $K/E_{j}$ is
$\fa_{t_{j}}$, with norm $\left| A_{t_{j}} \right| = W_{j}^{2}$.
Together with \eqref{eq:dihedral-disc}, this gives
\begin{align}
\label{eq:dihedral-products}
W_{j}^{2} = \Delta_{K}/\Delta_{E_{j}}^{2},\qquad W_{0}W_{1} = \pm D.
\end{align}

\begin{proposition}
\label{prop:dihedral-obstruction}
If $K$ is monogenic, $\ell \equiv 1\pmod{4}$, and inertia at $\ell$
is an even-order subgroup of $\langle r\rangle$, then $\ell$
splits in $F$.
\end{proposition}

\begin{proof}
The central involution $r^{m/2}$ belongs to inertia.
For $\fP \mid \ell$, we have $x_{i+m/2} \equiv x_{i}\pmod{\fP}$
and $y_{i+m/2} \equiv y_{i}\pmod{\fP}$.
Write the resulting residues as $a_{i},b_{i}$, with indices modulo $m/2$.
Then
\begin{align*}
\overline{W}_{j} = U_{j}^{2},\qquad
U_{j} = \prod_{i}\left( a_{i}-b_{i+j} \right).
\end{align*}
A rotation in the decomposition group fixes $U_{j}$, and a reflection
in the decomposition group multiplies it by $(-1)^{m/2}$.
Their product $U_{0}U_{1}$ is therefore fixed by any Frobenius lift and
belongs to $\bbF_{\ell}$.
Thus $W_{0}W_{1}$ reduces to a square in $\bbF_{\ell}$.
Inertia lies in the rotation subgroup, so $\ell \nmid D$.
Equation~\eqref{eq:dihedral-products} and the fact that $-1$ is a square
give $(D/\ell) = 1$, as required.
\end{proof}

For $D_{4}$, Proposition~\ref{prop:dihedral-obstruction} rules out
\begin{align}
\label{eq:forbidden}
I_{\fP} = \left\langle r^{2} \right\rangle,\qquad D_{\fP} \simeq C_{2}\times C_{2},
\qquad \ell \equiv 1\pmod{4}.
\end{align}
A Klein-four decomposition group contains a reflection, so its
image in $\Gal(F/\bbQ)$ is nontrivial, contrary to splitting.

\subsection{Counting \texorpdfstring{$D_{4}$}{D4}-extensions}
\label{subsec:dihedral-count}

Shankar--Varma \cite[Theorems 1--2]{SV} obtain the asymptotic formula
$N_{D_{4}}(X) \sim cX^{1/4}(\log X)^{2}$ and allow prescribed local conditions
at finitely many primes. Their ratio formula uses the following local masses.
Let $G_{\bbQ_{\ell}}$ denote the absolute Galois group of $\bbQ_{\ell}$.
For a local representation
$\rho:G_{\bbQ_{\ell}} \to D_{4}$, taken up to conjugacy, let $a_{\ell}(\rho)$
be the discriminant exponent in the regular degree-eight representation.
Its mass is
\begin{align*}
\frac{\ell^{-a_{\ell}(\rho)/4}}
{\left| C_{D_{4}}(\im \rho) \right|}.
\end{align*}

Recall that for a subgroup $H$ of a group $G$, we denote by $C_{G}(H)$ the
centraliser of $H$ in $G$.

For a fixed finite set of odd primes, the limiting proportion satisfying
automorphism-invariant local conditions is the product of the allowed
mass divided by the full mass at each prime.
All conditions at two and infinity are left unrestricted.

For odd $\ell$, wild inertia has trivial image under $\rho$.
Let $t$ and $u$ be the images under $\rho$ of a topological generator
of tame inertia and a lift of arithmetic Frobenius, respectively.
The conjugacy classes of local representations thus correspond bijectively
to the simultaneous conjugacy classes of pairs $(t,u) \in D_{4}^{2}$
satisfying $utu^{-1} = t^{\ell}$.
Since a conjugacy orbit has size $8/\left| C_{D_{4}}(\im \rho) \right|$, the total mass is obtained by summing the numerator of the mass over pairs and dividing by eight:
\begin{align*}
\begin{array}{c|r|r|c}
t&\#t&\#u\text{ for each }t&\text{contribution}\\ \hline
1&1&8&1\\
r^{2}&1&8&\ell^{-1}\\
\text{reflection}&4&4&2\ell^{-1}\\
r,r^{3}&2&4&\ell^{-3/2}
\end{array}
\end{align*}
The full mass is $1+3/\ell+\ell^{-3/2}$.
For $\ell \equiv 1\pmod{4}$, the forbidden type \eqref{eq:forbidden} has $t = r^{2}$ and $u$ a
reflection, giving mass $1/(2\ell)$.
Its limiting probability is therefore
\begin{align*}
\delta_{\ell} =
\frac{1}{2\ell\left( 1+3/\ell+\ell^{-3/2} \right)}.
\end{align*}
These local conditions depend only on the centre and the type of the
decomposition group, so are invariant under $\Aut\left( D_{4} \right)$.

For a fixed finite set $U$ of primes $\ell \equiv 1\pmod{4}$,
monogenic fields cannot satisfy \eqref{eq:forbidden} at any prime in $U$. Hence
\begin{align*}
\limsup_{X \to \infty}\frac{M_{D_{4}}(X)}{N_{D_{4}}(X)}
\leq \prod_{\ell \in U}\left( 1-\delta_{\ell} \right).
\end{align*}
Now $\delta_{\ell} \gg 1/\ell$, and the reciprocal sum over
$\ell \equiv 1\pmod{4}$ diverges. Enlarge $U$ after taking the upper
limit to obtain density zero. This completes Theorem~\ref{thm:other}.

To extend the density conclusion to other even dihedral groups, one
needs a counting theorem with the local specifications of
Proposition~\ref{prop:dihedral-obstruction}.

\section{Finiteness of monogenic Galois extensions}
\label{sec:finiteness}

\subsection{Groups with central elements of prime order}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
At a ramified $q \nmid n$, inertia contains an element of prime
order $\ell \mid n$. It is central and $\ell \geq 5$, so
Proposition~\ref{prop:central} restricts $q$ to the finite set
$\bigcup_{\ell \mid n,\ \ell\text{ prime}}\cA(n,\ell)$.
Adding the primes dividing $n$ gives fixed ramification support.
By \eqref{eq:localbound}, the discriminant is bounded, so Hermite's finiteness theorem \cite[III, (2.16)]{Neukirch} applies.
\end{proof}

This recovers Gras's finiteness theorem for abelian groups of degree coprime to six \cite[Theorem~1]{Gras84}.

\subsection{Composita with a fixed Galois field}

\begin{proposition}
\label{prop:fixedfactor}
Fix a nontrivial Galois extension $L/\bbQ$ and an integer $m > 1$.
There are only finitely many abelian extensions $E/\bbQ$ of degree $m$,
linearly disjoint from $L$, for which $LE$ is monogenic and there exists
a rational prime ramified in $L$ but not in $E$.
\end{proposition}

\begin{proof}
Put $A = \Gal(L/\bbQ)$ and $C = \Gal(E/\bbQ)$. Since $L$ and $E$
are linearly disjoint over $\bbQ$, restriction identifies
$G = \Gal(LE/\bbQ)$ with $A\times C$.
Let $S = \left\{ q:q \mid \Delta_{L} \right\}$.
For each rational prime $q$, let $I_{q}$ be the inertia group at a
chosen prime of $LE$ above $q$.
Choose $q_{0} \in S$ unramified in $E$ and $1 \neq g \in I_{q_{0}} \leq A$.
For $1 \neq t \in C$, the ideals $\fa_{g},\fa_{gt}$ are
supported above $S$:
outside $S$, inertia lies in $C$ and contains no conjugate of
either element. Thus $\left| A_{g} \right|,\left| A_{gt} \right| \in \cB(n,S)$.
At $q_{0}$, some conjugate of $g$, but none of $gt$, lies in inertia.
Thus $q_{0} \mid A_{g}$ and $q_{0} \nmid A_{gt}$, so $A_{g} \neq A_{gt}$.
For $q \notin S$ ramified in $E$, take $1 \neq t \in I_{q} \leq C$.
Lemma~\ref{lem:congruences} gives $q \mid A_{g}-A_{gt}$.
There are finitely many choices of norms and elements.
All such $E$ therefore have fixed finite ramification support.
The finitely many possibilities for the abelian group $C$ do not
affect the conclusion.
\end{proof}

\subsection{Abelian fields}
\label{app:abelian}

Gras \cite[Remark~2, p.~10]{Gras84} proves that if a monogenic abelian field has degree
$m\ell$, $\ell \geq 2m+3$ prime, then a tame prime supplying
$\ell$-inertia must be
\begin{align}
\label{eq:graslist}
q = 2j\ell+1,\quad 1 \leq j \leq m,\quad
j = 1\ \text{or}\ (j,m) > 1.
\end{align}
Akizuki--Ota \cite[p.~447, abstract]{AO} prove that if $N/k$ is Galois of $\ell$-power degree, $k/\bbQ$ is Galois,
all primes above $\ell$ are totally ramified in $N/k$, the first
relative ramification groups have nontrivial intersection, and
$\ell-1 \nmid 2[k:\bbQ]$, then $N/k$ has no relative power integral basis.

\begin{lemma}
\label{lem:wild}
Let $K/\bbQ$ be a monogenic Galois extension of degree $n$, and let
$\ell$ be a prime. If $\ell-1 \nmid 2n$, then
\begin{align*}
\bigcap_{\fP \mid \ell}G_{1}(\fP) = 1.
\end{align*}
If $K/\bbQ$ is abelian and $\ell \mid n$, put $m = n/\ell$.
If $\ell \geq 2m+3$, then the unique subfield of $K$ of degree
$\ell$ is unramified at $\ell$.
\end{lemma}

\begin{proof}
The intersection $U$ is a normal $\ell$-subgroup.
If nontrivial, put $k = K^{U}$.
In $K/k$, the relative decomposition, inertia, and first ramification
groups above $\ell$ are all $U$.
The result of Akizuki--Ota \cite[p.~447, abstract]{AO} applies, since $[k:\bbQ] \mid n$.
This contradicts $\cO_{K} = \cO_{k}[\alpha]$, which follows from
$\cO_{K} = \bbZ[\alpha]$.

For the second assertion, $\ell \geq 2m+3$ implies $\ell \nmid m$,
so the degree-$\ell$ subfield is unique since $K/\bbQ$ is abelian.
Also $\ell-1 > 2m$ and $(\ell-1,\ell) = 1$, so
$\ell-1 \nmid 2m\ell = 2n$. Since $G_{1}(\fP)$ is independent of
the choice of $\fP \mid \ell$, the first assertion gives
$G_{1}(\fP) = 1$. Any ramification in a degree-$\ell$ field at
$\ell$ would be wild.
\end{proof}

\begin{proposition}
\label{prop:degree87}
There are at most forty monogenic abelian fields of degree $87$.
\end{proposition}

\begin{proof}
Take $m = 3,\ell = 29$. By Lemma~\ref{lem:wild} and \eqref{eq:graslist},
the only possible ramified prime in the degree-29 subfield is $59$;
the other candidate in \eqref{eq:graslist} is $175$.
The degree-29 field $L$ is therefore the unique such subfield of
$\bbQ\left( \zeta_{59} \right)$, with conductor $59$.
The cubic factor $E$ cannot ramify at $59$, since $3 \nmid 58$,
so the ramification sets of $L$ and $E$ are disjoint.
For $1 \neq g \in \Gal(LE/E)$, tame ramification gives
$\Nm\left( \fa_{g} \right) = \left| A_{g} \right| = 59^{3}$.
At a prime $q$ ramified in $E$, choose $1 \neq t \in I_{q}$.
No inertia group contains the mixed element $gt$, so
$\fa_{gt} = \cO_{LE}$ and $\left| A_{gt} \right| = 1$.
The congruence of Lemma~\ref{lem:congruences} forces $q \mid 59^{6}-1$.
Now
\begin{align*}
59^{6}-1 = 2^{3} \cdot 3^{2} \cdot 5 \cdot 7 \cdot 29 \cdot 163 \cdot 3541.
\end{align*}
The only possible cubic ramification primes here are $3,7,163,3541$.
Thus $E$ has conductor dividing $9\cdot7\cdot163\cdot3541$.
The cubic character space has dimension four over $\bbF_{3}$,
so it has $\left( 3^{4}-1 \right)/2 = 40$ nontrivial kernels.
\end{proof}

Finally, Gras's classification of monogenic cyclic fields of prime degree \cite[\S5]{GrasPrime} says that for
a prime $\ell \geq 5$ there is at most one monogenic cyclic
degree-$\ell$ field: it exists exactly when $2\ell+1$ is prime,
and is then $\bbQ\left( \zeta_{2\ell+1} \right)^{+}$.

\section{Nonexistence of monogenic Galois extensions}
\label{app:local}

Put
\begin{align*}
\Ind(K) = \gcd_{\substack{\alpha \in \cO_{K}\\\bbQ(\alpha) = K}}
\left[ \cO_{K}:\bbZ[\alpha] \right],\qquad
J_{\ell}(f) = \frac{1}{f}\sum_{u \mid f}\mu(u)\ell^{f/u}.
\end{align*}
Here $\Ind(K)$ is the field index of $K$, and $J_{\ell}(f)$ counts
monic irreducible polynomials of degree $f$ over $\bbF_{\ell}$.

\begin{proposition}
\label{prop:capacity}
Let $K$ be a number field of degree $n$, and let $\ell$ be a rational prime.
Then $\ell \mid \Ind(K)$ if and only if, for some positive integer $f$, the number
of primes of residue degree $f$ above $\ell$ exceeds $J_{\ell}(f)$.
If $K/\bbQ$ is Galois, let $e$ and $f$ be the ramification index and
residue degree at the primes above $\ell$. Then $\ell \mid \Ind(K)$ if and only if
\begin{align*}
n > efJ_{\ell}(f).
\end{align*}
In either case, if $\ell \geq n$, then $\ell \nmid \Ind(K)$.
\end{proposition}

\begin{proof}
The algebra $\cO_{K}/\ell\cO_{K}$ is a product of local algebras
$\bbF_{\ell^{f}}[t]/\left( t^{e} \right)$, where $e$ and $f$ are the ramification index
and residue degree of the corresponding prime above $\ell$.
A coefficient field is obtained by lifting the roots of
$X^{\ell^{f}}-X$, and a uniformiser supplies $t$.
Each factor has a generator whose residue has any prescribed irreducible
polynomial of degree $f$: if $b$ generates the coefficient field,
then $b+t$ generates the factor, by Hensel lifting \cite[II, (4.6)]{Neukirch}.
The product is generated by one element precisely when different factors
can be assigned distinct residue minimal polynomials; this is the
Chinese remainder theorem for polynomial rings \cite[I, (3.6)]{Neukirch}.
Lifting a generator to $\cO_{K}$ gives an integral primitive element
of index prime to $\ell$, and conversely.
For Galois fields, the number of primes above $\ell$ is $n/(ef)$.
Finally $fJ_{\ell}(f) \geq \ell$, whereas $f$ times the number of primes
of degree $f$ is at most $n$; this proves the last assertion.
\end{proof}

Monogenicity implies $\Ind(K) = 1$, but the converse is false.

\subsection{Bounded exponent and semidirect products}
\label{subsec:bounded-exponent}

\begin{proposition}
\label{prop:exponent}
Let $G$ be a finite group of odd prime exponent $p$, let $K/\bbQ$ be a
$G$-extension, and let $\ell \neq p$ be a rational prime.
If $\ell \not\equiv 1\pmod{p}$, then $K$ is unramified at $\ell$, and
\begin{align*}
|G| > \ell^{p}-\ell\quad \Longrightarrow \quad \ell \mid \Ind(K).
\end{align*}
If $\ell \equiv 1\pmod{p}$, then
\begin{align*}
|G| > p\left( \ell^{p}-\ell \right)\quad \Longrightarrow \quad \ell \mid \Ind(K).
\end{align*}
Thus no noncyclic group of exponent three has a monogenic extension.
\end{proposition}

\begin{proof}
The group is a $p$-group. At $\ell \neq p$, tame inertia has order
$e = 1$ or $p$, and the residue degree is $1$ or $p$.
If $e = p$, the tame Frobenius relation forces
$p \mid \ell^{f}-1$, which in these cases implies $\ell \equiv 1\pmod{p}$.
Apply Proposition~\ref{prop:capacity}, using
$pJ_{\ell}(p) = \ell^{p}-\ell$.
For $p = 3,\ell = 2$, a noncyclic group has order at least nine, exceeding six.
\end{proof}

For a finite $p$-group let $d(G)$ be its least number of generators.
If its exponent divides $p^{u}$, then
\begin{align}
\label{eq:ranktest}
p^{d(G)} >
p^{c}\max_{0 \leq j \leq u}J_{\ell}\left( p^{j} \right)
\quad \Longrightarrow \quad \ell \mid \Ind(K),
\qquad
c = \begin{cases}3,&p = \ell = 2,\\2,&\text{otherwise}.\end{cases}
\end{align}
Indeed a decomposition group that is a $p$-group has at most two generators
in the tame case. In the wild case local reciprocity \cite[V, (1.4)]{Neukirch} and the Burnside
basis theorem \cite[Proposition~(3.9.1)]{NSW} bound its generator rank by two for odd $p$ and three
for $p = 2$.
For the Frattini subgroup $\Phi(G) = G^{p}[G,G]$, a decomposition subgroup
$D$ satisfies $\Phi(D) \subseteq \Phi(G)$; hence
$|D| \leq p^{c}|\Phi(G)|$.
The residue degree divides the exponent, so Proposition~\ref{prop:capacity} gives
\eqref{eq:ranktest}.
In particular, $2 \mid \Ind(K)$ for extensions with Galois group a $2$-group of exponent four and $d(G) \geq 5$.
For elementary abelian groups $C_{2}^{r}$, local reciprocity \cite[V, (1.4)]{Neukirch} bounds $D$
itself by eight, and Proposition~\ref{prop:capacity} gives $2 \mid \Ind(K)$ already for $r \geq 4$.

\begin{proposition}
\label{prop:fpf}
Let $p$ be a prime, let $r$ be a positive integer, and let $G = V\rtimes H$,
where $V = C_{p}^{r}$, $p \nmid |H|$, and every nonidentity element of $H$
acts fixed-point-freely on $V$.
Let $\Ord(H)$ be the set of element orders in $H$, including one.
Let $K/\bbQ$ be a $G$-extension and let $\ell \neq p$ be a rational prime
with $\ell \not\equiv 1\pmod{p}$. Put $t = \ord_{p}(\ell)$.
Then $\ell \mid \Ind(K)$ whenever
\begin{align*}
|G| > \max\left\{ |H|\max_{f \in \Ord(H)}J_{\ell}(f),\ pJ_{\ell}(p),\ ptJ_{\ell}(t) \right\},
\end{align*}
where the third term in the maximum is included only if $t \in \Ord(H)$.
\end{proposition}

\begin{proof}
Every element outside $V$ is conjugate into $H$, since $1-h$
is invertible on $V$ for $h \neq 1$.
The normaliser of a nontrivial subgroup of a complement lies in that
complement: its translation component must be fixed by a nonidentity
complement element, hence is zero.
Nontrivial wild inertia at $\ell \neq p$, or nontrivial tame inertia of
order prime to $p$, therefore forces $D$ inside a complement, giving the first
bound. If the prime is unramified, the decomposition group $D$ is
cyclic and has order either $p$ or an element order of $H$, covered by the first two bounds.
The remaining possibility for the tame inertia group is $C_{p}$.
The stabiliser of this subgroup in $H$ acts faithfully on it.
The Frobenius relation and $\ell \not\equiv 1\pmod{p}$ force a nontrivial
complement image. If $D\cap V$ exceeded inertia, the cyclic quotient
$D/I$ would have order divisible by $p$, forcing an element outside
$V$ of order divisible by $p$, impossible.
Thus $D\cap V = I$, and $D/I$ embeds in $\Aut\left( C_{p} \right)$
as the subgroup generated by multiplication by $\ell$. Hence
$|D/I| = t$ and $|D| = pt$.
Proposition~\ref{prop:capacity} proves the claim.
\end{proof}

This rules out monogenicity for, among others,
$C_{3}^{2}\rtimes C_{4}$, $C_{3}^{2}\rtimes Q_{8}$,
$C_{5}^{2}\rtimes C_{4}$, $C_{5}^{2}\rtimes C_{3}$, and $C_{3}^{4}\rtimes C_{5}$,
with the fixed-point-free actions; the bounds at two are respectively
$12,24,60,30,30$, below their orders.

For generalised dihedral groups $C_{p}^{r}\rtimes C_{2}$ with inversion action,
$p \geq 5,r \geq 2$, every prime $\ell < p$ with
$2p^{r-1} > J_{\ell}(p)$ divides $\Ind(K)$.
Indeed tame $p$-inertia would require
$\ell \equiv \pm1\pmod{p}$, impossible here;
other nontrivial inertia has $D = I = C_{2}$.
The unramified possibilities have residue degree $1,2,p$, and
Proposition~\ref{prop:capacity} gives the assertion. For $p = 3,r \geq 2$, the extra possibility at two
is $e = 3,f = 2,|D| = 6$; it gives $3^{r-1} > J_{2}(2) = 1$.
Thus $2 \mid \Ind(K)$ for extensions with these Galois groups.

\begin{proposition}
\label{prop:two-by-three}
For groups $C_{2}^{2r}\rtimes C_{3}$ with a fixed-point-free action of
$C_{3}$ on $C_{2}^{2r}$, $r \geq 2$,
$2 \mid \Ind(K)$ for every such extension $K$.
\end{proposition}

\begin{proof}
If $D$ at two lies in $V = C_{2}^{2r}$, local reciprocity \cite[V, (1.4)]{Neukirch} bounds its
order by eight, and $|D|J_{2}(f) \leq 16$.
Otherwise $D/W = C_{3}$, $W = D\cap V$, and its cyclic cubic subfield
over $\bbQ_{2}$ is unramified.
The square-class space of that field has dimension five; its
$C_{3}$-invariants have dimension three, by restriction and norm from
$\bbQ_{2}$. The nontrivial isotypic part has dimension two.
Kummer duality \cite[IV, (3.6)]{Neukirch} and fixed-point-freeness give $|W| \leq 4$.
Inertia equals $W$: its image in the unramified cubic quotient is
trivial, and a nonzero quotient of $W$ cannot be both fixed-point-free
and contained in the cyclic residue quotient. Thus $f = 3$ and
$|D|J_{2}(f) \leq 12\cdot2 = 24$.
But $|G| = 3\cdot4^{r} \geq 48$, so Proposition~\ref{prop:capacity} proves the claim.
\end{proof}

If $G = V\rtimes C_{q}^{s}$, where $V = C_{p}^{r}$ and $p$ and $q$
are distinct odd primes, set $B = 2^{pq}-2^{p}-2^{q}+2$.
Then $2 \mid \Ind(K)$ if $|G| > pB$; if $\ord_{p}(2) \neq q$,
already $|G| > B$ suffices.
At two the inertia group is cyclic and cannot have a $q$-part:
that subgroup embeds in the abelian quotient $G/V$, so is centralised
by $D$, contrary to the tame action by two.
Its order is therefore one or $p$, and the latter requires
$\ord_{p}(2) = q$.
All residue degrees divide $pq$, and
$\max_{f \mid pq}fJ_{2}(f) = B$. Apply Proposition~\ref{prop:capacity}.

\subsection{Symmetric and alternating groups}
\label{subsec:smallgroups}

\begin{lemma}
\label{lem:solvable}
Solvable subgroups of $S_{5},S_{6},S_{7},S_{8}$ have orders at most
$24,72,144,1152$, respectively. The corresponding bounds in
$A_{5},A_{6},A_{7}$ are $12,36,72$.
In $\PSL_{2}(7) \simeq \mathrm{GL}_{3}(2)$ the bound is $24$.
\end{lemma}

\begin{proof}
A solvable primitive permutation group is affine, so its degree is
a prime power \cite[Theorem~4.1A(i)]{DM}.
In prime degree it embeds in $\mathrm{AGL}_{1}(\ell)$.
In degree eight it embeds in $\mathrm{AGL}_{3}(2)$;
a solvable subgroup of $\mathrm{GL}_{3}(2)$ has order at most $24$.
For the latter fact use simplicity of the order-168 group and its
Sylow-seven normaliser of order $21$: a solvable subgroup divisible
by seven has order seven or $21$; otherwise its order is at most $24$.

Imprimitive transitive groups in degree six lie in
$S_{3}\wr S_{2}$ or $S_{2}\wr S_{3}$, of orders $72,48$.
In degree eight the bounds are $1152,384$, from the two block sizes.
For intransitive groups multiply the bounds over the orbits; the
largest bounds arise at $4+1,4+2,4+3,4+4$.
Intersecting the containing groups with the alternating groups
gives the stated alternating bounds.
\end{proof}

We also use the following two observations. If an isolated four-cycle
has image of order four in an abelian quotient of a solvable subgroup
preserving its support, the projection on that support is $C_{4}$.
The other possible groups $D_{4},S_{4}$ either invert the cycle or have
abelianisation of exponent two.
Similarly, an isolated five-cycle with order-five image forces a
five-letter orbit and projection $C_{5}$ in degrees at most eight.
A larger orbit would have size six, seven, or eight, where the
solvable transitive groups have order prime to five.
On five letters, a nontrivial affine complement would kill the
five-cycle in every abelian quotient.

\begin{theorem}
\label{thm:smallgroups}
No Galois extension with group
\begin{align*}
S_{5},S_{6},S_{7},S_{8},A_{5},A_{6},A_{7},\PSL_{2}(7)
\end{align*}
is monogenic. In each case $2 \mid \Ind(K)$ for every such extension $K$.
\end{theorem}

\begin{proof}
A decomposition group $D$ at two is solvable and the quotient group $D/I$ is cyclic
of order $f$. Thus $f$ divides an element order of $G$.
The values of $J_{2}(f)$ needed below include
\begin{align*}
\begin{array}{c|rrrrrrrrr}
f&1&2&3&4&5&6&7&12&15\\\hline
J_{2}(f)&2&1&2&3&6&9&18&335&2182 .
\end{array}
\end{align*}
For $S_{6},A_{6},A_{7}$, Lemma~\ref{lem:solvable} gives respectively
at least $10,10,35$ primes over two, exceeding every possible
$J_{2}(f)$ (the largest residue degrees are $6,5,7$).
For $S_{5}$, the bound of five primes handles all $f$ except five
and six. A cyclic quotient of order five forces $D = C_{5}$.
For six, a lift has type $3+2$; the group preserves those supports,
and inversion of the isolated three-cycle is impossible in the
cyclic quotient, giving $D = C_{6}$.
The numbers of primes are $24,20$, greater than $6,9$.
For $A_{5}$ only $f = 5$ needs this refinement, giving twelve primes.

For $S_{7}$, the general bound of $35$ handles $f \leq 7$.
At $f = 10$ the isolated five-cycle gives $|D| \leq 10$.
At $f = 12$, type $4+3$ forces the two supports to be invariant;
the preceding observation about an isolated four-cycle and inversion on the three-cycle give
$D = C_{4}\times C_{3}$. Thus there are at least $420 > 335$ primes.
The $f = 10$ inequality is even stronger since $J_{2}(10) = 99$.

For $S_{8}$, the bound of $35$ handles $f \leq 8$.
The other possibilities are $10,12,15$.
The preceding observation about an isolated five-cycle gives $|D| \leq 30$ for ten and
$|D| \leq 15$ for fifteen, sufficient in both cases.
For twelve, a lift has type $4+3+1$.
Intransitive orbit partitions $4+3+1,4+4,5+3,7+1$
give $|D| \leq 120$; the last partition is impossible, and the
preceding observation about an isolated four-cycle bounds the first two.
A primitive affine group in degree eight has no element of order
twelve: $\mathrm{GL}_{3}(2)$ has orders $1,2,3,4,7$, and an affine
lift can increase an element order by at most a factor two.
Blocks of size two are incompatible with a single three-cycle.
With two blocks of size four, a block interchange forces the
four-letter projection to contain a four-cycle and a three-cycle,
hence to be $S_{4}$, contradicting its order-four image in $D/I$.
Thus always $|D| \leq 120$, giving $40320/120 = 336 > 335$.

Finally for $\PSL_{2}(7)$, the bound of seven primes handles all
possible $f \neq 7$. For seven the cyclic quotient forces $D = C_{7}$,
giving $24 > J_{2}(7) = 18$ primes.
Proposition~\ref{prop:capacity} proves every assertion.
\end{proof}

\begin{proposition}
\label{prop:A9A11}
For every $A_{9}$- or $A_{11}$-extension $K$, we have $2 \mid \Ind(K)$.
\end{proposition}

\begin{proof}
The same affine and orbit arguments bound solvable subgroup orders
in $A_{9},A_{11}$ by $648,3456$, respectively.
For nine letters, the transitive groups are either affine of order
at most $432$, or contained in $S_{3}\wr S_{3}$, whose alternating
intersection has order $648$; intransitive bounds are at most $576$.
For eleven letters, transitive groups are affine of order dividing $110$.
Intransitive bounds follow from orbit partitions; the largest is
half of $1152\cdot6$, at $8+3$.
For the intervening degree ten, needed in this enumeration, the
transitive bounds are $800,768$ and the intransitive bound is $2304$.

In $A_{9}$, $|G|/648 = 280$ handles all residue degrees except
$12,15$. At fifteen, type $5+3+1$ forces a five-letter orbit
with projection $C_{5}$; the remaining projection is in $A_{4}$.
Thus $|D| \leq 60$ and there are at least $3024 > 2182$ primes.
At twelve, type $4+3+2$, the intransitive partitions
$4+3+2,4+5,6+3,7+2$ give $|D| \leq 480$, hence
$181440/480 = 378 > 335$.
A primitive affine group of degree nine has no order-twelve element:
its linear part in $\mathrm{GL}_{2}(3)$ would have order four or twelve;
the latter does not occur, and an order-four matrix has no eigenvalue
one, so all its affine lifts have order four.
In three blocks of size three, a lift of type $4+3+2$
interchanges two blocks and is a three-cycle on the third.
Its fourth power is an isolated three-cycle with order-three image
in $D/I$. Conjugate it onto an interchanged block.
The square of the original lift acts there as a transposition and
inverts it, impossible in an abelian quotient.
This excludes the transitive cases.

In $A_{11}$, the bound $19958400/3456 = 5775$ handles all possible
residue degrees at most fifteen. The remaining possibilities are
twenty and twenty-one.
At twenty, type $5+4+2$ forces a five-letter orbit: larger candidate
orbits are excluded by the bounds for solvable transitive groups in degrees
seven, nine, and eleven.
Its projection is $C_{5}$; the isolated $C_{5}$ lies in $D$,
so $D = C_{5}\times H$ with a solvable subgroup $H \leq A_{6}$.
Hence $|D| \leq 180$, giving $110880 > J_{2}(20) = 52377$ primes.
At twenty-one, type $7+3+1$, the orbit containing the seven-cycle
has size seven or eight (solvable transitive groups of degrees ten and eleven have orders
prime to seven).
For size seven its projection is $C_{7}$, giving $|D| \leq 84$.
For size eight the projection is an affine group with solvable linear part
inside $C_{7}\rtimes C_{3}$.
The cyclic order-seven image of the isolated cycle kills the
kernel to the linear part, so that part must be $C_{7}$.
The affine group has order at most $56$, and all its permutations are even.
Parity puts the remaining three-letter projection in $C_{3}$,
giving $|D| \leq 168$. Thus there are at least
$118800 > J_{2}(21) = 99858$ primes.
Apply Proposition~\ref{prop:capacity} throughout.
\end{proof}

\subsection{Abelian fields}
\label{subsec:abelian-nonexistence}

\begin{proposition}
\label{prop:degreeexclusion}
Fix an integer $m \geq 2$, and let $\ell \geq 2m+3$ be a prime.
In any monogenic abelian field of degree $m\ell$, every prime ramified in
its unique subfield of degree $\ell$ belongs to \eqref{eq:graslist}.
If all the integers in \eqref{eq:graslist} are composite, there are no such fields.
For each fixed $m$, this excludes infinitely many prime values of $\ell$.
\end{proposition}

\begin{proof}
The degree-$\ell$ subfield is unramified at $\ell$ by
Lemma~\ref{lem:wild}; all its other ramification is tame.
Equation~\eqref{eq:graslist} gives the list. A nontrivial field must ramify at a finite
prime, proving nonexistence when the list contains no primes.
For infinitude choose distinct odd primes $q_{j} > 2m$ and impose
$2j\ell+1 \equiv 0\pmod{q_{j}}$, $1 \leq j \leq m$.
The Chinese remainder theorem \cite[I, (3.6)]{Neukirch} gives a reduced residue class for $\ell$.
Dirichlet's theorem on primes in arithmetic progressions \cite[VII, (5.14)]{Neukirch} supplies infinitely many primes in it, and for
sufficiently large $\ell$ all listed integers are composite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:small-abelian-degrees}]
If $m \geq 2$, $\ell \geq 2m+3$ is prime and $m\ell < 100$, then
$m \leq 5$, since $m \geq 6$ would imply $\ell \geq 17$ and
$m\ell \geq 102$. Checking the primes $2m+3 \leq \ell \leq 99/m$ for
$2 \leq m \leq 5$, we obtain the following complete list of pairs for which every integer
in \eqref{eq:graslist} is composite:
\begin{align*}
\begin{array}{c c c l}
\toprule
m & \ell & m\ell & \text{Integers in \eqref{eq:graslist}, factored}\\
\midrule
2 & 17 & 34 & 5\cdot7,\ 3\cdot23\\
2 & 19 & 38 & 3\cdot13,\ 7\cdot11\\
3 & 19 & 57 & 3\cdot13,\ 5\cdot23\\
2 & 31 & 62 & 3^{2}\cdot7,\ 5^{3}\\
4 & 19 & 76 & 3\cdot13,\ 7\cdot11,\ 3^{2}\cdot17\\
5 & 17 & 85 & 5\cdot7,\ 3^{2}\cdot19\\
3 & 31 & 93 & 3^{2}\cdot7,\ 11\cdot17\\
2 & 47 & 94 & 5\cdot19,\ 3^{3}\cdot7\\
\bottomrule
\end{array}
\end{align*}
Proposition~\ref{prop:degreeexclusion} gives the first assertion.

For the second assertion, take $m = 2$. A prime $\ell \equiv 1\pmod{15}$
satisfies $\ell \geq 31$, and the two integers in \eqref{eq:graslist}
are $2\ell+1$ and $4\ell+1$, which are divisible by $3$ and
$5$, respectively. Both are composite, so
Proposition~\ref{prop:degreeexclusion} applies.
\end{proof}

\section{Outstanding questions}
\label{sec:open}

The results above settle all groups of orders three through nine.
They leave, among many others, $D_{5},A_{4},S_{4}$, other dihedral groups, and the central double covers $\SL_{2}\left( \bbF_{3} \right)$ and
$\SL_{2}\left( \bbF_{5} \right)$.

\subsection{Counting quotient fields}
\label{subsec:open-quotient}

For groups satisfying \eqref{eq:central-p}, the aim is to prove
\eqref{eq:summability}, for which \eqref{eq:radcriterion} suffices.
For $\SL_{2}\left( \bbF_{3} \right)$, $T = C_{2}$ and $G/T = A_{4}$.
Theorem~\ref{thm:fibres} applies; the missing step is to prove \eqref{eq:summability} for the liftable
$A_{4}$-quotients.
At tame inertia of order three in the quotient the weight exponent is
$4/3$; at quotient inertia of order two it is $3/2$.
A parametrisation using cyclic cubic fields and their class groups
may give the required bound.

For nonsolvable groups, one must also bound the contribution from any
exceptional quotients in Theorem~\ref{thm:fibres}, even if there are only
finitely many.

\subsection{Groups not satisfying \texorpdfstring{\eqref{eq:central-p}}{the centrality condition}}
\label{subsec:open-inertia}

For $A_{4},S_{4}$, and most dihedral groups, smallest-order inertia need
not be central. The argument using twists by $T$-valued characters then does not apply.
Proposition~\ref{prop:dihedral-obstruction} suggests looking instead for a global norm identity
that forbids local types of total probability comparable to $1/\ell$.
A counting theorem allowing prescribed local conditions at finitely many primes would then turn that obstruction
into density zero.

For a generalised dihedral group $A\rtimes C_{2}$ with $A$ abelian of odd order,
suppose $\cO_{K} = \bbZ[\alpha]$. For each reflection $t$, the calculation in
Section~\ref{sec:s3} gives
\begin{align*}
\Nm_{K/K^{A}}(\alpha-t\alpha) = \pm\sqrt{\Disc\left( K^{A} \right)},\qquad
A_{t} = -\Disc\left( K^{A} \right).
\end{align*}

\subsection{$S_{n}$ for $n \geq 9$}
\label{subsec:large-symmetric}

Theorem~\ref{thm:smallgroups} proves nonexistence of monogenic
$S_{5},\ldots,S_{8}$-extensions. For larger symmetric groups we have the following result.

\begin{proposition}
\label{prop:largeSn}
For every $n \geq 9$, there are infinitely many Galois $S_{n}$-extensions
$K/\bbQ$ with $\Ind(K) = 1$.
\end{proposition}

\begin{proof}
Choose a partition of $n$ whose least common multiple $u$ satisfies
$2^{u-1} > n!$, realisable as a squarefree factorisation over every prime
field. Such partitions are obtained from the following initial parts
by adding the unused number of letters as one part:
\begin{align*}
\begin{array}{c|c}
n &\text{initial parts}\\\hline
9&4,5\\
10 \leq n \leq 11&2,3,5\\
12 \leq n \leq 19&3,4,5\\
20 \leq n \leq 40&4,7,9\\
41 \leq n \leq 255&5,7,8,9 .
\end{array}
\end{align*}
The initial orders are $20,30,60,252,2520$; comparison
at the interval endpoints gives the inequality.
For $n \geq 256$, take the largest powers of two and three at most $n/2$,
and add the remainder. Their product exceeds $n^{2}/24$, while
$n^{2}/24-1 > n\log_{2}n \geq \log_{2}(n!)$.
The construction repeats a degree at most twice, never degree two;
there are enough distinct irreducibles of every prescribed degree
over every prime field.

At each prime $\ell < n!$, prescribe this squarefree factorisation
for a monic degree-$n$ polynomial.
At three larger primes prescribe types
$(n),(n-1,1),(2,1,\ldots,1)$.
The Chinese remainder theorem \cite[I, (3.6)]{Neukirch}, applied to the coefficients, realises all prescriptions.
The Galois group is transitive, contains a $(n-1)$-cycle, hence is
doubly transitive, and contains a transposition; it is therefore $S_{n}$.
In its splitting field, each $\ell < n!$ is unramified with residue
degree $u$. Since
$uJ_{\ell}(u) > 2^{u-1} > n!$, we have $\ell \nmid \Ind(K)$.
By Proposition~\ref{prop:capacity}, no prime $\ell \geq n!$ divides $\Ind(K)$.
To obtain infinitely many fields, impose in addition Eisenstein
conditions at a new prime unramified in all previously constructed
fields \cite[I, \S6, Proposition~17 and its corollary]{Serre}. This preserves all earlier congruences but forces new ramification.
\end{proof}

To prove Conjecture~\ref{conj:density} for $S_{n}$, $n \geq 9$, using common index
divisors, one would need to show that the fields with $\Ind(K) = 1$ have
density zero, or treat the monogenic fields among them separately.

\subsection{Suggestions for further work}

Useful contributions would include:
\begin{enumerate}
\item verification or simplification of the proofs of Theorems~\ref{thm:other}
(for $S_{3}$) and~\ref{thm:fibres};
\item sharper weighted counts of $A_{4}$-extensions, especially in
families admitting a central double cover;
\item counting results for other dihedral groups with prescribed local conditions at finitely many primes;
\item new global restrictions on conjugate differences when inertia
is not central;
\item identification of earlier occurrences of the deductions in this
report, or of stronger published results.
\end{enumerate}
We intend to prepare independently checked, human-written accounts,
beginning with the abelian case.

\end{document}